\documentclass[11pt]{article}
\usepackage[a4paper,margin=29mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,microtype,tikz,array}
\usepackage[hidelinks,pdfencoding=auto]{hyperref}
\usepackage{bookmark}
\hypersetup{pdfauthor={Obinna Okechukwu},
 pdftitle={Limits and stochastic order of conditional inter-departure times in the M/G/s queue}}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1 \pdftrailerid{}\fi
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\ind}{\mathbf 1}

\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\sbar}{\overline F}
\newcommand{\load}{\nu}
\newcommand{\st}{\le_{\mathrm{st}}}
\title{Limits and stochastic order of conditional\\
inter-departure times in the \(M/G/s\) queue}
\author{Obinna Okechukwu}
\date{}
\begin{document}
\maketitle

\begin{abstract}
We study the time to the next departure from a stationary first-come, first-served \(M/G/s\) queue after a departure leaves \(n\) customers. Veeger, Kerner, Etman and Adan computed the limiting mean for two-phase Coxian services and conjectured how aging affects the limit and the order in \(n\). For \(s\ge2\) and nonexponential service of mean \(m\), the limit is below \(m/s\) for increasing failure rate and above \(m/s\) for decreasing failure rate whenever it exists. Both proposed stochastic orders fail. We identify the limiting arrivals and completions on bounded intervals. With positive limiting hazard, conditioning weights recent completions separately on each server and yields independent renewal processes with different past and future laws. At zero limiting hazard, some servers can remain silent throughout the observation. We determine the mixing probabilities for a class of power tails and construct a smooth decreasing hazard with a continuum of subsequential means. For two servers we characterize stochastic increase for mixtures of two exponentials. With Erlang services of at least three stages, the mean changes direction infinitely often at sufficiently low load.
\end{abstract}
\noindent\textbf{Keywords.} Multiserver queue, inter-departure time, residual service, failure rate, renewal process, phase-type distribution.

\medskip
\noindent\textbf{2020 Mathematics Subject Classification.}
Primary 60K25. Secondary 60K05, 60J27.

\section{Introduction}\label{intro}

Two continuously busy servers that average three time units per job produce a departure every \(1.5\) time units on average. Suppose each job needs three independent exponential stages of rate one and arrivals are Poisson of rate \(1/5\). After a departure leaving a very long queue, the mean time to the next departure tends to \(1.288831519\ldots\), a reduction of \(14.08\%\). Yet increasing the number left behind from 15 to 16 \emph{increases} the mean by just over \(3\cdot10^{-6}\). The sign of the bias alone gives no order between successive levels.

Consider a stationary first-come, first-served queue with \(s\ge2\) identical servers. Arrivals form a Poisson process of rate \(\lambda>0\). The service times are independent copies of a positive random variable \(S\), independent of the arrivals. Write \(F\) for its law, \(\sbar(t)=\PP(S>t)\), \(m=\E S\), \(\load=\lambda m<s\) and \(\rho=\load/s\). Let \(N\) count everyone present, including jobs in service. Sample by frequency from departures leaving exactly \(n\) customers. Denote the ensuing gap by \(D_n\) and its mean by \(d_n\). We write \(U\st V\) if \(\PP(U>x)\le\PP(V>x)\) for all \(x\).

Veeger, Kerner, Etman and Adan \cite[Sections 3--4]{V} asked whether increasing failure rate (IFR) forces \(\lim d_n<m/s\) and \(D_{n+1}\st D_n\) for \(n\ge s\), with both inequalities reversed for decreasing failure rate (DFR). They explicitly assume existence for the first comparison. For a service density \(f\), we use monotone versions of the hazard \(h=f/\sbar\) on the interval of positive survival. Monotonicity allows constant stretches. Services are absolutely continuous there, with a possible terminal atom in the IFR case. The exponential law belongs to both classes and gives equality throughout by memorylessness. With one server the next service is fresh whenever \(n\ge1\).

\begin{theorem}[Conditional means and stochastic order]\label{summary}
For nonexponential services the following statements hold.
\begin{enumerate}
\item Under IFR, \(d_n\) converges to a value strictly below \(m/s\). The same conclusion holds for constant service.
\item Under DFR,
\[
 \liminf_{n\to\infty}d_n\ge m/s,\qquad \limsup_{n\to\infty}d_n>m/s.
\]
The limit exists if the hazard stays bounded away from zero. For every \(1<\load<s\) a smooth strictly decreasing hazard tending to zero can give nonconvergence, even with all moments finite.
\item Both proposed stochastic orders fail already for two servers. A three-stage Erlang service gives \(d_{15}<d_{16}\) and a mixture of two exponentials gives \(d_7>d_8\).
\end{enumerate}
\end{theorem}

Table~\ref{bias} illustrates the effect of conditioning. In the last row the job takes rate \(1/10\) with probability \(1/10\) and rate \(5\) otherwise. At \(\lambda=.3\) the mean service time is \(1.18\) and the conditional gap tends to \(0.660901946186\ldots\), about \(12.02\%\) above \(0.59\). The decrease from level 7 to 8 is only \(5.8231\cdot10^{-9}\). These biases concern a particular departure in a model of the output process. The stationary throughput remains \(\lambda\).

\begin{table}[ht]
\centering
\caption{Percentage change \(100(d/(m/2)-1)\) for two servers, where \(d=\lim d_n\). Each column fixes utilization \(\rho\) by taking \(\lambda=2\rho/m\). All Erlang stages have rate one.}\label{bias}
\small
\renewcommand{\arraystretch}{1.08}
\begin{tabular}{lrrrrr}
\toprule
Service law & \(.15\) & \(.30\) & \(.50\) & \(.80\) & \(.95\)\\
\midrule
Erlang, 2 stages & \(-13.05\) & \(-9.03\) & \(-5.48\) & \(-1.83\) & \(-0.43\)\\
Erlang, 3 stages & \(-20.28\) & \(-14.08\) & \(-8.60\) & \(-2.89\) & \(-0.67\)\\
Erlang, 4 stages & \(-24.83\) & \(-17.31\) & \(-10.61\) & \(-3.59\) & \(-0.84\)\\
Erlang, 8 stages & \(-33.30\) & \(-23.46\) & \(-14.54\) & \(-4.97\) & \(-1.17\)\\
Exponential & \(0\) & \(0\) & \(0\) & \(0\) & \(0\)\\
Two-rate mixture & \(+12.42\) & \(+10.19\) & \(+7.25\) & \(+2.88\) & \(+0.72\)\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Which services does a long queue select?}
At a departure leaving \(n\ge s\), one server draws a fresh service. Each of the other \(s-1\) servers brings a residual time into the race for the next completion. For comparison, an ordinary stationary renewal process has residual survival
\[
 H(x)=m^{-1}\int_x^\infty\sbar(t)\,dt.
\]
If the other clocks independently had this law, the mean gap would be \(\int_0^\infty\sbar H^{s-1}=m/s\), by differentiating \(H^s\). Thus the question is how the observed level changes the competing residuals.

Write \(p_n=\PP(N=n)\) at an ordinary time. Suppose \(p_{n+1}/p_n\to1/R\). A recent history with two arrivals and one completion began one level lower than it ended. Conditioning on its final level multiplies its relative weight by \(R\). In general a history with \(b\) arrivals and \(c_i\) completions at server \(i\) receives weight
\[
 R^b\prod_{i=1}^s R^{-c_i}.
\]
The arrival factor has expectation \(e^{\lambda(R-1)t}\) in time \(t\). Dividing this rate equally among the servers suggests the compensation rate \(\theta=\lambda(R-1)/s\). A completed service of length \(u\) then carries weight \(e^{\theta u}/R\). The largest \(R\ge1\) for which \(\E e^{\theta S}\le R\) is the one that occurs. Usually equality normalizes the changed law. If the transform stops first, the missing probability describes a service stretching indefinitely into the past.

The factorization still leaves dependence through the initial ages. Stationarity tells us what happens when all clocks run for the same time. To identify their joint law we need separate times. A one-sided renewal estimate lets us put every choice of durations between two common durations after a long shift. This gives independence even when the changed service law has mass at infinity. If \(R=1\), the weight disappears. A clock then either reaches renewal equilibrium or has no points on the observation window. The number of clocks still running determines the bias. If \(\load>s-1\), even one silent server lets the line grow. The construction of nonconvergence uses \(s-1\) silent servers, so it only requires \(\load>1\).

\subsection{Relation to earlier work}
One approximation associated with Tijms, van Hoorn and Federgruen \cite{T} assigns the next gap the distribution of \(S/s\) at busy levels, as formulated by Miyazawa \cite[Section~3.2, assumption (T.2)]{M86}. This gives precisely the benchmark mean above. Whitt \cite{Wh} studies the output process as the number of servers and the offered load grow. We fix both and condition on a large observed level.

Adan and Haviv \cite[Sections 3--4]{AH} studied the conditional age and residual of the customer in service in the \(M/G/1\) queue. Kerner \cite[Theorems 1--2]{K} proved that the residual inherits the failure-rate class and is stochastically ordered in the level. Fralix \cite{Fr} also treats customers waiting in line. At a multiserver departure one conditions on a completion and samples its surviving companions. Even for two servers the distribution of the single companion can turn around.

For phase-type service, Neuts and Takahashi \cite[p.~447, after Theorem~1]{N} identified asymptotic independence of the residuals seen by an arrival to a long \(GI/PH/c\) queue. Poisson sampling \cite{W} gives the corresponding time observation here. Veeger et al.\ \cite[Proposition~1 and the discussion following it]{V} obtained the two-phase Coxian limit using the geometric expansion of Adan and Resing \cite{AR}, and pointed out convergence for general phase-type service. Our limit theorem treats general monotone hazards, including a finite transform at the end of its domain, and describes the joint input and output on both sides of the observation.

Sections~\ref{levels} and~\ref{clocks} derive the conditional law and its sign. Section~\ref{heavy} treats a hazard tending to zero, with the estimates for Theorems~\ref{powerthm} and~\ref{bandthm} in Appendices~\ref{appB} and~\ref{appC}. Section~\ref{constant} deals with deterministic service. For finite phases the same \(R\) is a pole of the stationary generating function. Section~\ref{spectral} shows how a second pole can affect a measured gap. Sections~\ref{tworate} and~\ref{erlang} give the exact two-rate criterion and the Erlang reversals. Appendix~\ref{cert} verifies the three-stage example directly. Together these results prove Theorem~\ref{summary}.

\section{How conditioning weights the recent past}\label{levels}
Let \(\beta=\lim_{t\to\infty}h(t)\), taking \(\beta=\infty\) for bounded support. Averaging the hazard gives \(-t^{-1}\log\sbar(t)\to\beta\). With \(M(u)=\E e^{uS}\), set
\begin{equation}\label{root}
 R=\max\{r\ge1:M(\lambda(r-1)/s)\le r\},\quad
 \theta=\lambda(R-1)/s,\quad z=1/R,\quad \kappa=s\theta .
\end{equation}
The set is closed by Fatou's lemma and bounded by Jensen's inequality. If \(\beta=0\), only \(R=1\) is possible. Otherwise stability gives \(R>1\) by differentiation at one. Strict convexity gives \(M(\theta)=R\) unless \(\theta=\beta<\infty\), where strict inequality is possible.

Give the servers uniformly permuted labels. Let \(\mu_n\) be the law of their service ages given \(N=n\ge s\). Conditional on the ages and the history of starts and completions, the current service draws have been tested only for survival to their respective ages. Their residuals are therefore independent, with
\[
 \PP(X_a>x)=\sbar(a+x)/\sbar(a)
\]
at age \(a\). Draw waiting customers' services at their starts. We use \(\|\cdot\|_{\rm TV}\) for the supremum of probability differences over events.

Upcrossings and downcrossings of an edge alternate. By Poisson sampling \cite{W}, the intensity of departures leaving \(n\) is \(\lambda p_n\). At those departures \(D_n\st S\) for \(n\ge s\), giving uniform integrability. We use the following accounting rule also for unbounded intervals. The expected number of intervals covering zero equals the intensity of starts times the mean length at a typical start. Indeed integrate over all possible start times, using stationarity and Tonelli's theorem. The same integration shows that moving each mark from one event to its matched event preserves its intensity.

Appendix~\ref{appA} gives the empty-cycle construction and the laws of large numbers used below. There are no tied completions almost surely. Starting from empty, each completion time is an arrival time plus a sum of services on one server since it last became busy. Concurrent jobs on different servers trace to distinct arrivals. Conditioning on the independent lists of service draws and taking the countable union over possible lists proves the assertion even for atoms. Each \(p_n\) is positive, by starting empty and placing \(n\) arrivals in a sufficiently short interval.

\subsection{The ratio at consecutive levels}
Sadowsky and Szpankowski \cite{SD} and Sadowsky \cite{S2} study geometric and logarithmic tails in heterogeneous queues. In Miyazawa's exponent formula \cite[equation (3.1) and Theorem~3.1 of the preprint]{M}, put the level parameter equal to \(\log r\). Poisson input contributes \(\lambda(1-r)\) and each identical server contributes the inverse of \(M\) at \(r\), capped at \(\beta\). The last nonnegative sum occurs at \(r=R\), giving exponent \(\log R\). A logarithmic estimate alone allows oscillations between adjacent levels. The Poisson arrivals behind the first waiting customer give the additional regularity, even for marks.

\begin{proposition}[Level and mark ratios]\label{ratio}
For every fixed integer \(j\), as \(n\to\infty\),
\begin{equation}
 \frac{p_{n+j}}{p_n}\longrightarrow R^{-j},\qquad
 \norm{\mu_{n+j}-\mu_n}_{\rm TV}\longrightarrow0. \label{rat}
\end{equation}
The second conclusion also holds for the residual vectors and for the laws of \(D_{n+j}\) and \(D_n\) at their respective departures.
\end{proposition}

\begin{lemma}\label{exp}
The stationary level satisfies \(\log\PP(N\ge n)=-n\log R+o(n)\).
\end{lemma}
\begin{proof}
For \(\beta>0\), let \(q(r)=\sup\{u\in[0,\beta): M(u)\le r\}\). This is the inverse of \(M\) until the possible plateau at \(\beta\). Thus \(sq(r)>\lambda(r-1)\) for \(1<r<R\), with equality at \(R\).

For the upper estimate when \(R>1\), fix \(1<r<R\) and choose \(\lambda(r-1)/s<u<q(r)\). For a server busy throughout, let \(C_a(t)\) count completions by \(t\) starting at age \(a\). The first residual \(X_a\) has survival \(\sbar(a+x)/\sbar(a)\). Its \(u\)-exponential moment is bounded uniformly in \(a\). In the increasing case \(X_a\st S\). In the decreasing case \(X_a\) is bounded in stochastic order by an exponential variable of rate \(\beta\). For a fresh server write \(C_0\). Since \(C_a(t)=j\) implies the first \(j+1\) durations including \(X_a\) sum to more than \(t\),
\begin{equation}\label{discount}
 \E r^{-C_a(t)}\le e^{-ut}\frac{\sup_b\E e^{uX_b}}{1-M(u)/r}.
\end{equation}

If all servers remain busy until \(t\), the level changes by arrivals minus the sum of the independent counts. Otherwise the final level is at most \(s\) plus the arrivals. Dropping event restrictions on the respective positive bounds gives, for some fixed large \(t\),
\[
 \E[r^{N(t)}\mid\text{initial state}]\le c\,r^{N(0)}+K,\qquad c<1.
\]
In fact the coefficient of \(r^{N(0)}\) is bounded by a constant times \(e^{(\lambda(r-1)-su)t}\). To integrate without assuming a moment, cap both sides at \(L\), using concavity of the cap on the left. Subtract the stationary capped expectation. On \(r^{N(0)}>L\) the capped difference is nonpositive, and on its complement it is at most \(K-(1-c)r^{N(0)}\). Thus \(\E r^N<\infty\). Apply Markov's inequality and let \(r\uparrow R\). For \(R=1\) the upper bound is automatic.

For the reverse estimate, start empty, a stationary event of positive probability. Until time \(t\), each server completes at most as many jobs as if continuously busy with the same list of service draws. Thus \(N(t)\ge A(t)-\sum_i C^{(i)}_0(t)\), with \(A\) the Poisson input. At an interior root \(\theta<\beta\), change the input rate to \(\lambda R\) and the service law to \(e^{\theta x}dF(x)/R\), of mean \(m_\theta=M'(\theta)/R\). Under this law the lower bound divided by \(t\) tends to
\[
 v=\lambda R-s/m_\theta>0.
\]
Strict convexity gives \(s<\lambda M^\prime(\theta)\), which proves the sign. The log likelihood of the original law relative to the changed law, observing the input and each list through its first partial sum exceeding \(t\), is
\[
 \lambda(R-1)t-A(t)\log R+
 \sum_i[(C^{(i)}_0(t)+1)\log R-\theta T^{(i)}_{C^{(i)}_0(t)+1}],
\]
where \(T^{(i)}_j\) is the sum of the first \(j\) draws. This formula follows by multiplying the likelihoods on each possible list length. The law of large numbers for sums, applied also to the two sums bracketing \(t\), gives likelihood logarithm per unit time tending to \(-v\log R\). Take \(t=n/(v-\epsilon)\). With changed probability tending to one the level reaches at least \(n\) at time \(t\) and the likelihood is at least \(e^{-t(v\log R+\epsilon)}\). Let \(\epsilon\downarrow0\).

At the endpoint \(\theta=\beta<\infty\), including \(\beta=0,\ R=1\), require the first service on each list to exceed \(t\), at cost \(\sbar(t)^s\). Change just the arrival rate to \(\lambda R\) and take \(v=\lambda R\). The logarithmic cost per unit time is \(s\beta+\lambda R\log R-\lambda(R-1)=v\log R\).
\end{proof}

The unmarked service-start identity below is a form of distributional Little's law applied to the waiting line \cite{KS,DL}. Its marked version uses the fact that later arrivals cannot influence the tag up to its service start.

\begin{proof}[Proof of Proposition~\ref{ratio}]
Let \(K_j(v)=e^{-v}v^j/j!\). At a typical arrival, write \(W\) for its wait until service starts and \(U\) for its time until reaching the head of the waiting line (take \(U=W=0\) if service is immediate). At elapsed time \(u\in[U,W)\) all later arrivals are waiting behind it. They have no influence on the servers. Thus
\begin{equation}
 p_{s+1+j}\mu_{s+1+j}(E)
 =\lambda\int_0^\infty K_j(\lambda u)
 \PP(U\le u<W,\ \text{ages at }u\in E)\,du.                         \label{mix}
\end{equation}
Indeed, integrate over the possible time \(-u\) of the tagged arrival at rate \(\lambda\,du\). Each qualifying time has exactly one tag. At a departure leaving \(s+j\) the newly starting job has waited a positive time, and precisely the arrivals during its wait are behind it. Matching starts to arrivals in stationary counts gives
\begin{equation}
 p_{s+j}=\E[\ind_{\{W>0\}}K_j(\lambda W)].                          \label{dep}
\end{equation}
This second mixture permits a mark determined by the other services at the start and the fresh draw, in particular \(D_{s+j}\). The competing services and the new draw determine the next gap independently of later arrivals.

For \(R>1\), first use \(b_j=\PP(N\ge s+1+j)\). Summing \eqref{dep} gives
\(b_j=\int_0^\infty K_j(v)\PP(\lambda W>v)\,dv\), by integrating the Poisson mass up to \(\lambda W\). Then \(\log b_j=-j\log R+o(j)\) by Lemma~\ref{exp}. For \(R=1\) use \(b_j=p_{s+j}\) itself. To obtain the same log estimate, start empty and require exactly \(n\) arrivals by \(t=n/\lambda\) and the first \(s\) draws to exceed \(t\). This has probability \(\exp(-o(n))\), by the tail exponent zero and the factorial estimate \(\log(n!)=n\log n-n+O(\log n)\) from integral comparison.

In both cases \(a_j=\log(j!b_j)\) is convex by Cauchy--Schwarz for the mixing measure. Sandwich \(a_{j+1}-a_j\) between secant slopes from indices \(\lfloor(1\pm\epsilon)j\rfloor\). Subtracting \(\log j\) gives bounds \(-\log R+O(\epsilon)+o(1)\) by the factorial estimate. Thus \(b_{j+1}/b_j\to1/R\). For \(R>1\) taking first differences preserves this ratio. This proves the scalar ratio.

For \eqref{mix} or \eqref{dep}, reuse \(b_j\) for its point probabilities. Under the mixing measure biased by \(K_j(v)\), the first two moments of \(v/j\) are \((j+1)b_{j+1}/(jb_j)\) and \((j+1)(j+2)b_{j+2}/(j^2 b_j)\), using the corresponding index origin. Hence \(v/j\to 1/R\) in mean square. Since \(K_{j+1}/K_j=v/(j+1)\), moving one level higher just reweights the biased law by \(v/\E v\), which tends to one in \(L^1\). Iterating finitely many times proves the total variation assertion. Taking marginals gives \eqref{rat} and its gap version.
\end{proof}

\subsection{Time sampling and departure sampling}\label{local}

Given ages distributed as \(\mu_n\), start \(s\) continuously busy clocks, independent conditional on these ages. Use \(C_i(t)\) for counts, \(C(t)=\sum C_i(t)\), \(Y(t)\) for the new age vector, and \(\E_n\) for this experiment. Independently run the arrival process. Write \(G_v\) for the time from a completion at \(v\) to the next one in the combined list.

\begin{lemma}[Local conditioning]\label{locallemma}
For any fixed \(T>0\) and bounded measurable function \(b\),
\begin{equation}
 \mu_n b=e^{\kappa T}\E_n[z^{C(T)} b(Y(T))]+o(1).                     \label{stat}
\end{equation}
When \(R=1\) take \(z=1\). A corresponding identity for a bounded function \(l\) of the next gap is
\begin{equation}
 \lambda T\,\E l(D_n)
  =\E_n\sum_{0<v\le T} e^{\kappa v} z^{C(v)} l(G_v)+o(1),          \label{palm}
\end{equation}
where the sum runs over all completions, \(C(v)\) includes the point at \(v\), and the errors are uniform for tests bounded by one. At \(R=1\) both identities also hold with time conditioning on \(N\ge n\) and departure conditioning on at least \(n\) customers left behind.
\end{lemma}
\begin{proof}
Start in stationarity at time zero and divide the time-\(T\) mass at level \(n\), or the expected marked number of departures leaving \(n\) in \((0,T]\), by \(p_n\). A history ending at \(n\) at the observation time \(v\) must have started at \(n+C(v)-A(v)\) if the servers stayed busy. For fixed counts replace its initial age measure by \(\mu_n\) and its relative probability by \(R^{A(v)-C(v)}\) by \eqref{rat}. Integrating the independent arrivals gives \(\E R^{A(v)}=e^{\kappa v}\). After a departure at the target level the next gap is exactly that of the continuously busy system.

In time \(T\) the actual completion count is bounded in law, uniformly over the starting ages and level, by \(s\) plus the sum of \(s\) fresh renewal counts using future draws. This bound is independent of the input and has moments of every exponential order, since
\(\PP(C_0(T)\ge j)\le e^{uT}(\E e^{-uS})^j\) for any \(u>0\).
For starting level \(n+i\) the contribution requires at least \(|i|\) arrivals plus completions in total. The ratios \(p_{n+i}/p_n\) are bounded by \(K^{|i|}\) for a fixed \(K\), by \eqref{rat} and positivity of the finitely many lower levels. Thus large offsets and counts are uniformly negligible, even with a count factor in \eqref{palm}. With bounded offsets and counts the servers stay busy for all large \(n\). These bounds justify both replacements.

For tail conditioning average over \(j\ge n\) with weights \(p_j/\PP(N\ge n)\).
\end{proof}

\section{Independent renewal processes at a high level}\label{clocks}
The two sampling rules in Lemma~\ref{locallemma} give different initial conditions. Time sampling chooses a point inside a service on each server. Departure sampling replaces one of those services by a fresh draw. We first describe the entire limiting experiment. Convergence on a bounded window means weak convergence of the ordered event times with their labels, including the number of points.

\begin{theorem}[Conditional renewal processes]\label{product}
Assume a monotone hazard, \(\beta>0\) and nonconstant service. Put \(F_*(dy)=z e^{\theta y}\,dF(y)\), assigning missing probability to infinity, and define
\begin{equation}
 g(x)=\frac{\theta e^{-\theta x}}{1-z}
 \left(1-z\int_{(0,x]} e^{\theta u}\,dF(u)\right),
 \qquad B(x)=\int_x^\infty g(u)\,du.                      \label{g}
\end{equation}

At an ordinary time zero given \(N=n\), the residuals converge to independent variables with density \(g\). On every fixed window about zero the arrivals and the individual completion processes converge jointly as follows.

The input has independent Poisson pieces, of rate \(\lambda R\) in the past and \(\lambda\) in the future. It is independent of the \(s\) service clocks. The clocks are independent copies of the following process. Let \(A\) be the time back to the last completion, \(X\) the time forward to the next one. For finite \(u>0\),
\begin{align}
 \PP(A\in du,\ X>x)&=\frac{\lambda}{s}e^{\theta u}\sbar(u+x)\,du, \notag\\
 \PP(A=\infty,\ X>x)&=\frac{1-zM(\theta)}{1-z}e^{-\theta x}. \label{joint}
\end{align}
Beyond the first completion going forward, the successive spacings have law \(F\). Beyond the first going backward, they have law \(F_*\). These extensions are independent given the central pair. An infinite spacing means that there are no more points in that direction. The forward marginal \(X\) has density \(g\).

At a departure leaving \(n\), the future clocks converge to one fresh service and \(s-1\) independent residuals with density \(g\), each followed by independent ordinary services. In particular,
\begin{equation}
 \PP(D_n>x)\ \longrightarrow\ \sbar(x) B(x)^{s-1},
 \qquad d_n\ \longrightarrow\ \int_0^\infty \sbar(x)B(x)^{s-1}\,dx.       \label{prod}
\end{equation}

The limiting mean is strictly below \(m/s\) for IFR and strictly above \(m/s\) for DFR, except for exponential service.
\end{theorem}

Figure~\ref{two-sides} shows the distinction between a completed past service and the interval containing zero. The former contributes its entire duration to the exponential weight. For the latter only the elapsed part contributes. At an endpoint root even the last completion can recede to the infinite past.
\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
 \draw[->](-6.15,0)--(6.15,0);
 \foreach \u in {-5.65,-3.82,-1.65,2.15,3.55,5.65}
   \fill(\u,0) circle (1.6pt);
 \draw[densely dashed](0,-.25)--(0,1.05);
 \node[below] at (0,-.23){\(0\)};
 \foreach \p/\q/\r in {-5.65/-3.82/F_*,-3.82/-1.65/F_*,-1.65/0/A,0/2.15/X,2.15/3.55/F,3.55/5.65/F}{
  \draw[<->] (\p,.36)--node[above]{\(\r\)}(\q,.36);
 }
 \node[below] at (-1.65,-.06){\(-A\)};
 \node[below] at (2.15,-.06){\(X\)};
\end{tikzpicture}
\caption{One server, with a finite last age. The marks are completions. The pair \((A,X)\) has law \eqref{joint}. Outside it the backward and forward spacings have laws \(F_*\) and \(F\), respectively.}\label{two-sides}
\end{figure}

\subsection{A one-sided estimate for a single server}\label{oneclock}

For a single clock set
\[
 L_a(t)=\E z^{C_a(t)},\qquad V_a(t)=e^{\theta t} L_a(t),\qquad
 B_a(t)=e^{\theta t}\PP(X_a>t).
\]

Discounting a completion by \(z\) and compensating at rate \(\theta\) need not produce a limit bounded away from zero. We only need to control the effect of a fixed additional time.
\begin{lemma}\label{shift}
Under the hypotheses of Theorem~\ref{product},
\begin{equation}
 \limsup_{t\to\infty}\ \sup_{a:\sbar(a)>0}
 \frac{V_a(t+u)}{V_a(t)}\le1 \qquad (u\ge0\text{ fixed}).             \label{one}
\end{equation}
\end{lemma}
\begin{proof}
Write \(S_*(a)=1-F_*((0,a])\) and \(\phi(a)=e^{\theta a}\sbar(a)/S_*(a)\) on the support of the age. For the age \(A_*(t)\) of a fresh process with this law,
\begin{equation}
 V_0(t)=\E_*\phi(A_*(t)),\qquad
 V_a(t)= B_a(t)+z\int_{(0,t]}e^{\theta x}V_0(t-x)\,\PP(X_a\in dx).  \label{renew}
\end{equation}
The first identity follows by multiplying the changed densities of all completed intervals and the survival of the current one. The second conditions on the first completion. In particular \(0<\phi\le 1/z\), and
\begin{equation}
 \phi(a)^{-1}=z\E e^{\theta X_a}
        +(1-zM(\theta))\,e^{-\theta a}/\sbar(a).                    \label{phi}
\end{equation}

For a decreasing hazard, a renewal age started at zero is stochastically nondecreasing in time. We give the failure-rate coupling \cite[Section~2]{Lind}, since the changed renewal law can be defective. At ages \(a\le b\) run a common reset with intensity \(h(b)\) and a younger-only reset with intensity \(h(a)-h(b)\), increasing both ages at unit speed between resets. Waiting times for the two clocks are obtained by integrating these intensities until independent unit exponentials are reached, restarting at each event. This preserves order and gives the required hazards. Locally integrable singularities at zero are allowed. There is no explosion since each marginal has independent positive durations after its first reset. Comparing the fresh process to a time-shifted copy proves the assertion. This works also for a defective law with a decreasing hazard.

For DFR, \(X_a\) is stochastically increasing in \(a\), by the integrated hazard formula. Also \(h\ge\beta\ge\theta\). Both terms in \eqref{phi} are nondecreasing, so \(\phi\) decreases. The new hazard \(z h(a)\phi(a)\) decreases as well. Hence \(V_0\) is nonincreasing. In \eqref{renew}, \(B_a\) is nonincreasing, and the convolution has two nonnegative nonincreasing factors, \(k_a(x)=z h(a+x)B_a(x)\) and \(V_0\).

For any such factors \(f_1,f_2\), write \(I(t)=\int_0^t f_1(x)f_2(t-x)\,dx\). Split the integral for \(I(t+u)\) at \(y\) and \(y+u\), \(0<y<t\). The two outer pieces together are at most \(I(t)\), by shifting the right piece back by \(u\). The middle piece is at most \(u f_1(y)f_2(t-y)\). Averaging over \(y\) gives
\[
 I(t+u)\le(1+u/t)I(t).
\]
This proves \eqref{one} uniformly, without requiring a finite mean under the changed law.

For IFR, \(\theta<\beta\) and \(zM(\theta)=1\). Indeed, for finite \(\beta\), \(\sbar(t)\ge e^{-\beta t}\), so \(M(\beta)=\infty\). The residuals shorten with age. Thus \(1\le\phi(a)\le1/z\), and the new law has increasing hazard \(zh\phi\) up to any terminal atom. In particular all its residuals are stochastically bounded by a fresh draw.

We prove convergence of \(V_0(t)\) directly. The new density is bounded below on some closed interval \([b,c]\subset (0,\infty)\) of positive length, since the original hazard is nondecreasing and the law is not a point mass. Choose \(K\) so that every initial age has probability at least \(1/2\) of a reset by \(K\). The density component of a sum of \(j\) fresh durations is bounded below on every compact subinterval of \((jb,jc)\) by convolution of the positive lower bounds on \([b,c]\). Choose a small \(d>0\) with \(S_*(d)>0\), then \(j\) large and \(T\) with \([T-K-d,T]\subset(jb,jc)\). Following a first reset by \(K\), take \(j\) more durations and require no further reset by \(T\). The age distribution at \(T\) from every starting age therefore dominates a common positive constant times Lebesgue measure on \((0,d)\).

Subtracting this common part shows that the time-\(T\) transition contracts total variation by a fixed factor less than one. Comparing the age laws at \(t\) and \(t+v\) by applying \(\lfloor t/T\rfloor\) common steps gives a difference tending to zero uniformly in \(v\ge0\). Hence \(V_0(t)\) tends to some \(c_0\ge1\). The uniform exponential moment of \(X_a\) at any rate strictly between \(\theta\) and \(\beta\) now gives
\[
 V_a(t)=c_0 z\,\E e^{\theta X_a}+o(1)
\]
uniformly in \(a\), by splitting the integral in \eqref{renew} at \(t/2\). This proves \eqref{one}.
\end{proof}

\subsection{From one duration to separate durations}
The stationary identity concerns a common time. The next step supplies the missing degrees of freedom.

\begin{lemma}\label{squeezethm}
For each fixed \(\mathbf u\in[0,\infty)^s\),
\begin{equation}\label{squeeze}
 J_n(\mathbf u):=\int\prod_{i=1}^s V_{a_i}(u_i)\,\mu_n(d\mathbf a)\longrightarrow1 .
\end{equation}
\end{lemma}
\begin{proof}
Applying \eqref{stat} with the product in \eqref{squeeze} as test function gives, by the renewal property and \(\kappa=s\theta\),
\[
 J_n(\mathbf u)=J_n(t\mathbf1+\mathbf u)+o(1)
\]
for fixed \(t\). In particular \(J_n(t\mathbf1)\to1\). Set \(U=\max_i u_i\). Lemma~\ref{shift} applied to the increments \(u_i\) and \(U-u_i\) gives some \(\epsilon_t\downarrow0\) such that
\[
 (1+\epsilon_t)^{-s}J_n((t+U)\mathbf1)
 \le J_n(t\mathbf1+\mathbf u)\le(1+\epsilon_t)^s J_n(t\mathbf1).
\]
First send \(n\) to infinity and then \(t\) to infinity.
\end{proof}

\subsection{Recovering residuals, gaps and the past}
\begin{proof}[Proof of Theorem~\ref{product}]
For a single initial age \(a\), set \(U_a(t)=(1-L_a(t))/(1-z)\). Expanding by the number of completions shows that \(U_a(t)\) is the sum over \(j\ge0\) of \(z^j\) times the probability that \(X_a\) and \(j\) fresh durations sum to at most \(t\). Consequently
\[
 \PP(X_a\le t)=U_a(t)-z\int_{(0,t]} U_a(t-x)\,dF(x).
\]
Apply this linear operation separately in each coordinate. By \eqref{squeeze}, also with some durations set to zero, products of \(L\)'s have limiting expectations \(\prod_i e^{-\theta u_i}\). Bounded convergence therefore gives independent residuals in the limit. The limiting marginal distribution function is
\[
 \frac{1-e^{-\theta t}-z\int_{(0,t]}(1-e^{-\theta(t-x)})\,dF(x)}{1-z},
\]
with density \eqref{g}.

The density is nonnegative since \(zM(\theta)\le1\), and has mass one by integrating \eqref{g} in either order.

Start a single busy clock with this residual law. Its discounted count expectation is \(e^{-\theta t}\), by the same inversion (iterate the convolution, whose factor \(z<1\)). Its residual at \(v\), weighted by \(z^{C(v)}\), has measure \(e^{-\theta v}g(x)\,dx\), since testing the next count over \(t\) gives \(e^{-\theta(v+t)}\), and inversion again identifies the measure. Its expected completion measure weighted by \(z^{C(v)}\) has density \(z\theta e^{-\theta v}/(1-z)\), by differencing \(e^{-\theta v}\) at the jumps of the count.

Pass to these independent clocks in \eqref{palm}. For bounded continuous gap tests this is justified by truncating the counts as in Lemma~\ref{locallemma}. For fixed service lists the event times vary continuously with the initial residuals except for ties or a hit at \(T\), null events under the independent densities. A strict gap test at a terminal atom also works because the completing server's new duration is unchanged as the initial residual varies, and a competing residual hits the threshold with probability zero. At a completion of server \(i\), its next duration is fresh, while the other \(s-1\) discounted residual measures supply their respective factors \(e^{-\theta v}B(x)\). Hence the limiting right side for the survival test is
\[
 s\int_0^T e^{\kappa v}\frac{z\theta e^{-s\theta v}}{1-z}\,
        \sbar(x) B(x)^{s-1}\,dv
 =\lambda T\,\sbar(x) B(x)^{s-1}.
\]
This proves \eqref{prod}.

The ratio of \(g(x)\) to the density \(\sbar(x)/m\) of the ordinary residual is \(m\theta\phi(x)^{-1}/(1-z)\). It decreases for increasing hazard and increases for decreasing hazard, by \eqref{phi}. A monotone density ratio crosses one at most once up to an interval of equality, so \(B\le H\) or \(B\ge H\), respectively. The inequality is strict somewhere inside the support unless service is exponential. Indeed equality of the densities forces \(\phi\) constant there. In \eqref{phi} this forces \(\E e^{\theta X_a}\) constant. Stochastic ordering and strict increase of the exponential then force the residual laws themselves to agree, so \(\sbar(a+x)=\sbar(a)\sbar(x)\), which gives exponential survival. Finally
\[
 \int_0^\infty \sbar(x) H(x)^{s-1}\,dx=m/s
\]
by differentiating \(H^s\).

To recover the past, the calculation of Lemma~\ref{locallemma} works with a bounded test of the histories on \([-T,0]\). Before averaging the arrivals, its weight is \(R^{A_T}z^{C_T}\), where \(A_T,C_T\) count arrivals and completions in that window. The Poisson factor changes the rate to \(\lambda R\) and leaves \(e^{s\theta T}\). By the inversion above the starting residuals converge to the independent density \(g\). We may therefore run each clock for time \(T\) with weight \(e^{\theta T}z^{C_i(T)}\). Future input and service draws retain their own laws. For a fixed future horizon the chance of exhausting the queue vanishes by the count bound in Lemma~\ref{locallemma}. The same truncation and absence of ties used for the gap justify this passage for bounded continuous tests of finite event lists. At departures the same argument applies to joint tests of the fresh draw and the other residuals. A fresh duration that places a point exactly at a window endpoint stays fixed when the competing residuals vary.

For a single clock with a completion in the window, denote the time from \(-T\) to its first completion by \(y\), the complete intervening spacings by \(v_1,\ldots,v_j\), and the age at zero by \(u=T-y-\sum v_i\). The weighted law, including the event \(X>x\), factors as
\[
 \underbrace{e^{\theta y}g(y)}_{\theta S_*(y)/(1-z)}
 \prod_{i=1}^j \big[z e^{\theta v_i}dF(v_i)\big]\,
 z e^{\theta u}\sbar(u+x)\,du .
\]
Here changing from \(y\) to \(u\) has unit absolute Jacobian. Read the factors from right to left. Since \(z\theta/(1-z)=\lambda/s\), they describe exactly the finite-age law and backward spacings above, including survival \(S_*(y)\) over the leftover interval. With no completion the weighted probability is \(e^{\theta T} B(T+x)\). As \(T\to\infty\), \eqref{g} and bounded convergence give the second line of \eqref{joint}. This also verifies consistency for every finite window by partitioning according to the last point.
\end{proof}

If \(V\) is the limiting delay until a server first frees up at a high ordinary level, then \(\PP(V>x)=B(x)^s\). More generally, if \(C_0(t)\) is a fresh renewal count and \(C_g(t)\) starts with density \(g\), the probability generating function of the future departure count in time \(t\) after a high departure is
\[
 \E v^{C_0(t)}\,\big(\E v^{C_g(t)}\big)^{s-1},\quad 0\le v\le1.
\]
This determines the law of the time to the \(k\)th future completion for every fixed \(k\). It does not assume that the successive gaps are independent.

\begin{example}[A defective backward law]\label{defective}
Let \(s=2\), \(\lambda=1\) and \(\sbar(x)=e^{-x}(1+x)^{-3}\). Here \(h(x)=1+3/(1+x)\), \(M(1)=1+\int_0^\infty(1+x)^{-3}\,dx=3/2\), and \(M(q)=\infty\) for \(q>1\). Equation~\eqref{root} gives \(\theta=\beta=1\) and \(R=3\). Thus \(F_*\) has missing mass \(1/2\), whereas \eqref{joint} gives \(\PP(A=\infty)=3/4\). Substitution gives
\[
 B(x)=e^{-x}\left(\frac34+\frac{1}{4(1+x)^2}\right),\qquad
 d=\int_0^\infty \sbar B\simeq0.20638103,\quad m/2\simeq0.14908684 .
\]
\end{example}

\begin{corollary}[An interior root without a hazard order]\label{interior}
Suppose \(S\) has a density bounded below by a positive constant on some interval of positive length. Suppose also that for some \(\theta,\eta>0\),
\[
 R=M(\theta),\qquad \lambda(R-1)=s\theta,\qquad
 \sup_{a:\sbar(a)>0}\E e^{(\theta+\eta)X_a}<\infty .
\]
Then the process and gap laws in Theorem~\ref{product} hold. A nonconstant monotone function \(a\mapsto\E e^{\theta X_a}\) gives the strict mean comparison in its own direction, above \(m/s\) if increasing and below if decreasing. Every bounded absolutely continuous law with the stated density lower bound meets the moment and root conditions.
\end{corollary}
\begin{proof}
Section~\ref{levels} uses only \(M^{-1}\) on \([1,R]\) and the given moment bound in the interior-root case. In the proof of Lemma~\ref{shift} the tilted residual tail at age \(a\) is
\[
 \frac{\E[e^{\theta X_a}\ind_{\{X_a>K\}}]}{\E e^{\theta X_a}}
 \le e^{-\eta K}\sup_b\E e^{(\theta+\eta) X_b}.
\]
Hence a common \(K\) works in the contraction argument of Section~\ref{oneclock}. Formula \eqref{phi} bounds \(\phi\) above and away from zero, so exactly the same argument proves \eqref{one}. The product and inversion steps use no ordering of the hazard. Here \(g(x)/(\sbar(x)/m)\) is proportional to \(\E e^{\theta X_x}\) by \eqref{phi}. This proves the comparison.
\end{proof}

\section{When the failure rate tends to zero}\label{heavy}

Suppose throughout this section that \(h\) decreases to zero. Write \(P_n=\PP(N\ge n)\) and let \(\widehat D_n\) denote the gap following a departure leaving at least \(n\) customers. Its mean is
\[
 \widehat d_n=P_n^{-1}\sum_{k\ge n} p_kd_k.
\]
Here \(R=1\), so the local identities carry no exponential weight. A very old job can now occupy a server throughout any fixed observation window. We call a server \emph{active} in the limit if its age stays finite in the limiting law on \([0,\infty]\).

\begin{theorem}[Mixture over active servers]\label{mixthm}
Use either exact-level or tail conditioning. Every sequence of levels tending to infinity has a subsequence on which the following limits hold. At an ordinary time the active servers form a random subset, uniform conditional on its size \(J\). Given the subset, their completion processes on bounded windows are independent stationary renewal processes with service law \(F\). The other servers have no points. The arrivals form an independent Poisson process of rate \(\lambda\).

Write \(\alpha_j=\PP(J=j)\). For the future after a sampled departure the subset is biased by \(J/\load\), one uniformly chosen active server restarts, and the others continue in equilibrium. For \(D\) denoting \(D_n\) or \(\widehat D_n\) respectively,
\begin{equation}\label{mixlim}
 \E J=\load,\qquad
 \PP(D>x)\longrightarrow\sum_{j=1}^s\frac{j\alpha_j}{\load}\sbar(x)H(x)^{j-1},
 \qquad \E D\longrightarrow\frac{1-\alpha_0}{\lambda}.
\end{equation}
\end{theorem}

\begin{proof}
Start a renewal process with age density \(\sbar(a)/m\) and the corresponding conditional residual. Integrating over the age gives first residual density \(\sbar(x)/m\). The renewal density of the delayed process is \(1/m\), since
\(\sbar(t)/m+\int_0^t (1/m)\,dF(x)=1/m\).
Iterating the renewal equation gives uniqueness on finite windows, the remainder for a bounded candidate being bounded by a constant times the probability of arbitrarily many renewals. Equivalently, the convolution series telescopes by counting the unique interval covering \(t\). A last renewal at \(t-a\) then gives the claimed age density for \(a<t\), and no renewal gives it for \(a\ge t\). In the ordered coupling used to prove Lemma~\ref{shift} a fresh and a stationary age agree from the stationary process's first reset onwards, which is finite almost surely. This gives convergence in total variation.

Uniformly over starting ages, a clock at time \(t\) is consequently close, in the sense of bounded continuous tests on the compactified age space \([0,\infty]\), to a mixture of the stationary age and \(\infty\). Indeed, if it has not reset, its age is at least \(t\). The probability of a first reset in \((t-K,t]\) is at most \(K/(t-K)\) for \(t>K\) because the first residual density is decreasing. An earlier reset leaves at least \(K\) time units to approach stationarity. Let \(K\to\infty\) after \(t\to\infty\).

Apply \eqref{stat} with \(z=1\) to either exact levels or tails. From any sequence of levels tending to infinity one can extract a subsequence for which the joint ages converge to a mixture over subsets of servers. Given the subset, its members have independent stationary ages, and all others are at \(\infty\). To see this, take a further sequence of observation times tending to infinity sufficiently slowly that the error in \eqref{stat} goes to zero. The offset proof there is uniform over tests bounded by one at each fixed time. Conditional on the starting ages, use the preceding independent one-clock approximations and pass to a convergent subsequence of the finitely many mixing weights. Uniform continuity on the compact product justifies replacing all no-reset ages by \(\infty\).

At a finite age \(a\) the residual survival \(\sbar(a+x)/\sbar(a)\) is continuous in \(a\) and tends to one at infinity. The stationary ages thus give independent residuals with survival \(H\), and the other residuals diverge. Start at \(-T\) in the history calculation of Theorem~\ref{product}. Since \(R=1\), the convergence of the residuals along this same subsequence gives the asserted process on every fixed window. Counts are uniformly integrable by Lemma~\ref{locallemma}.

In \eqref{palm} each active process contributes \(T/m\) points in expectation. At a point the completing process has a fresh service and the other processes are independent of it. Taking \(l=1\) gives \(\lambda T=T\E J/m\). Taking a survival test gives the second formula in \eqref{mixlim} and the same argument works for joint tests of the future clocks. Integrating \(\sbar H^{j-1}\) gives \(m/j\), which proves the last formula.
\end{proof}

Every subsequential mean is a convex combination of \(m/j\), \(1\le j\le s\). For the lower bound \(m/s\) to be attained, all the ordinary-time mass must lie on \(J=0,s\). We will exclude this possibility for tail conditioning by showing that periods of complete silence force a comparable amount of time with exactly one active server.

\subsection{The first departure of a high excursion}
\begin{proposition}[A quantitative strict bound]\label{strict}
For \(0<\delta<\load\), put \(c=\delta/(1+\delta)^2\). Every tail limit in Theorem~\ref{mixthm} satisfies \(\alpha_1\ge c\alpha_0\). In particular,
\[
 \limsup_n d_n\ \ge\ \liminf_n\widehat d_n
 \ \ge\ \frac{\load+(s-1)c}{\lambda(s+(s-1)c)}>\frac ms .
\]
\end{proposition}

\begin{proof}
An excursion begins at the upcrossing into \(N\ge n\) and ends at the next downcrossing. Let \(L\) be the time from entry to the first departure and \(\E_\uparrow\) expectation at a typical entry. The high time partitions into these opening intervals and gaps begun at departures leaving at least \(n\) customers. By interval coverage,
\begin{equation}\label{opening}
 P_n=\lambda p_{n-1}\E_\uparrow L+\lambda P_n\widehat d_n .
\end{equation}
On a subsequence realizing the mixture, the opening fraction tends to \(\alpha_0\). Openings of length at most any fixed \(B\) contribute at most \(B\lambda p_{n-1}/P_n\to0\) by \eqref{rat}, summed over arbitrarily many fixed offsets.

Condition on the ages at entry. Write \(h_i(t)\) for each initial job's hazard \(t\) units later if still in service, \(b(t)=\sum_i h_i(t)\), and \(Q(t)=\PP(L>t\mid\text{entry ages})\). The density of a first finish at \(t\) with every other initial job surviving until \((1+\delta)t\) is at least
\[
 \sum_i h_i(t)Q((1+\delta)t)\ \ge\
 b((1+\delta)t)Q((1+\delta)t).
\]
Indeed replacing the finishing job's survival to \(t\) by survival to the later time can only decrease the product. The second inequality is decreasing hazard. Multiplying by \(t\) and integrating from \(B\) upwards, the change of scale gives the lower bound
\[
 (1+\delta)^{-2}\E_\uparrow[L\ind_{\{L\ge(1+\delta)B\}}]
\]
after averaging at entry. This compares lengths directly, even for very heavy tails.

Fix \(\epsilon>0\) small enough that \(\delta/m<\lambda-2\epsilon\). Choose \(K\) with \(\E\min(S,K)>(1-\epsilon/2)m\). Given a finish of the specified kind at \(t\), the arrivals and the completing server's fresh list are independent of the tests on the initial jobs. With probability at least \(1-\epsilon\), uniformly for all sufficiently large \(t\), the following events hold. There are at least \((\lambda-\epsilon)t\) arrivals by \(t\). In the next \(\delta t\), the newly freed server, run continuously, completes at most \((\lambda-2\epsilon)t\) further jobs and spends at least fraction \(1-\epsilon\) of this interval at age at most \(K\). These assertions follow from the laws of large numbers for arrivals, durations and rewards \(\min(S,K)\).

For \(t\ge B\) with \(B\) sufficiently large, the reserve of arrivals keeps the system above the threshold throughout this extension, even after subtracting the first departure. Successful extensions are therefore disjoint. For a high time chosen by occupation, the conditional probability of one age at most \(K\) and every other age at least \(B\) is bounded below by
\[
 \frac{\lambda p_{n-1}}{P_n}\,
 \frac{\delta(1-\epsilon)^2}{(1+\delta)^2}
 \E_\uparrow[L\ind_{\{L\ge(1+\delta)B\}}].
\]
First pass to the subsequence and then let \(B\to\infty\). The lower bound tends to \(c(1-\epsilon)^2\alpha_0\). The event has limiting probability at most \(\alpha_1\), since the finite ages have continuous laws. Let \(\epsilon\downarrow0\). Now
\[
 s-\load=\E(s-J)\ge s\alpha_0+(s-1)\alpha_1
 \ge (s+(s-1)c)\alpha_0 .
\]
Apply \eqref{mixlim} and use that \(\widehat d_n\) averages \(d_k\) over \(k\ge n\).
\end{proof}

\subsection{Convergence and nonconvergence}
Large-delay estimates for heavy-tailed queues distinguish regimes by how many servers must be removed to overload the rest \cite[Theorems 1.2--1.4 of the preprint]{FK}. Bazhba et al.\ \cite[Theorem~3.1]{Bz} analyze the creation of a large queue from empty for Weibull-type tails. Here we need stationary occupation of a single level and the ages observed during that occupation.

\begin{theorem}[Power tails]\label{powerthm}
Suppose the failure rate decreases to zero, \(s-1<\load=\lambda m<s\), and for some \(\eta>0\)
\begin{equation}
 \sbar(t)=O(t^{-1-\eta}),\qquad
 \liminf_{t\to\infty}\sbar(2t)/\sbar(t)>0 .                 \label{power}
\end{equation}
The assumptions include \(\sbar(t)=(1+t/b)^{-\alpha}\) for every \(b>0,\ \alpha>1\). Then \(p_n\) is bounded above and below by fixed positive multiples of \(\sbar(n)\). In the limiting stationary window the active count has law
\[
 \PP(J=s-1)=s-\load,\qquad \PP(J=s)=\load-s+1.
\]
Consequently the gap law converges by \eqref{mixlim} and \(d_n\to1/\lambda\). The same limits hold for tail conditioning.
\end{theorem}
A single long service leaves \(s-1\) servers with positive net input. While that job is present, the remaining queue passes a given level only a bounded expected number of times on a unit grid. With all servers working normally, the drift reverses. Appendix~\ref{appB} uses these two facts to bound \(p_n\) and exclude two simultaneous infinite ages. The identity \(\E J=\load\) then fixes the two weights.

\begin{theorem}[A continuum of subsequential means]\label{bandthm}
For every \(s\ge2\) and every prescribed \(\lambda,m\) with \(1<\load=\lambda m<s\), there is a mixture of exponential services with mean \(m\), all polynomial moments finite and a smooth strictly decreasing hazard tending to zero, for which the cluster sets of \emph{both} \(d_n\) and \(\widehat d_n\) contain
\begin{equation}
 \left[\frac{1-(1-\load/s)^s}{\lambda},\ \frac{1}{\lambda}\right].     \label{band}
\end{equation}
In particular, existence in Conjecture 1 cannot be deduced from decreasing hazard.
\end{theorem}

A tiny proportion of extremely slow jobs can fill the queue while leaving one server able to work. Farther in the tail of any fixed finite mixture, the product law takes over. By making the new component rarer and slower at each step we keep both observations, at larger and larger levels. For example, at \(s=2,\lambda=3/2,m=1\), the interval in \eqref{band} is \([5/8,2/3]\). Appendix~\ref{appC} carries out the construction. At its intermediate levels \(s-1\) slow jobs suffice to build a queue, whereas a long opening interval requires all \(s\) jobs to be slow. In the far tail of each finite mixture, \eqref{g} gives residual mass \(1-\rho\) escaping to infinity as the slow rate tends to zero. The independent product puts mass \((1-\rho)^s\) on complete silence, which explains the left endpoint.

\section{Deterministic service}\label{constant}
If \(S=m\) almost surely, a busy server returns to the same phase every \(m\) time units. Crommelin's \(M/D/s\) kernel \cite{CR,JL} then works for \emph{any} residual event.

\begin{proposition}\label{det}
For constant service the gap laws converge and \(\lim d_n<m/s\).
\end{proposition}
\begin{proof}
Let \(q_n(E)\) be the stationary mass at \(n\ge2s\) with residual vector in \(E\). Starting at any \(j\ge2s\) and observing one period later preserves this vector and adds \({\rm Poisson}(\lambda m)-s\) to the level. Starting below \(2s\) contributes a source \(b_n(E)\) with an entire generating function by the Poisson tail bound. Consequently \(Q_E(w)=\sum_{n\ge2s}q_n(E)w^n\) satisfies
\[
 [w^s-e^{\lambda m(w-1)}]Q_E(w)=w^s\sum_{n\ge2s}b_n(E)w^n-P_E(w),
\]
where the polynomial \(P_E\) discards transitions ending below \(2s\). On the closed unit disk possible singularities are removable by boundedness. For \(1<|w|<R\), \(e^{\lambda m(|w|-1)}<|w|^s\). The only denominator zero on \(|w|=R\) is the simple root \(R\), since \(\lambda m(R-1)=s\log R\). Removing its pole and bounding the coefficients on a slightly larger circle gives \(q_n(E)=c(E)R^{-n}+O((R')^{-n})\) for some \(R'>R\), uniformly in \(E\).

For \(E=(0,m/(2s))^s\) the source has positive mass at arbitrarily high levels, by starting empty and placing all arrivals early in the period. Weighting the one-period transitions by \(R^{n-j}\) gives a random walk with steps \({\rm Poisson}(\lambda m R)-s\), killed below \(2s\). Its drift is positive by the slope at \(R\), so from a sufficiently high source it survives forever with positive probability. Summing its iterates gives \(Q_E(R)=\infty\), hence \(c(E)>0\). The conditional residual laws therefore converge in total variation.

Order the residuals as \(t_1<\dots<t_s\) and put \(t_{s+1}=t_1+m\). By \eqref{palm} with \(T=m\), the limiting gap law averages the gaps \(t_{i+1}-t_i\) with weights \(w_i=z^i e^{\kappa t_i}\), normalized after averaging. Because \(e^{\kappa m}=R^s\), we have \(w_{s+1}=w_1\) and
\[
 \sum_{i=1}^s w_i e^{\kappa(t_{i+1}-t_i)}
 =R\sum_{i=1}^s w_{i+1}=R\sum_{i=1}^s w_i .
\]
Thus the limiting gap \(D\) satisfies \(\E e^{\kappa D}=R\). On \(E\) the first gap is less than \(m/(2s)\), so equality in Jensen's bound \(\E D\le\log R/\kappa=m/s\) is impossible.
\end{proof}

\section{The limiting pole and the direction of approach}\label{spectral}
The renewal argument identifies the limiting experiment. For finite phase-type services we can ask which correction to this experiment is large enough to determine the first differences. A pole of the matrix inverse can disappear when multiplied by the boundary row. Even a pole present in the level probabilities can cancel between the numerator and denominator of a measured quantity.

Use a finite transient generator \(T\), initial probability row \(\alpha\) and completion column \(b=-T\mathbf1\). A job moves among the transient states until it exits, then a fresh job starts in law \(\alpha\) if work is waiting. Write \(X^\oplus\) for the sum of the actions of \(X\) on the \(s\) individual coordinates of an ordered tuple, leaving all other coordinates unchanged. Put \(J=T^\oplus,\ K=(b\alpha)^\oplus\). Discard unreachable phases and use exchangeable labels. Let \(\pi_n\) be the unnormalized stationary row on tuples at level \(n\ge s\), and \(B_0\) the row of mass from level \(s-1\) with a fresh phase appended and the labels permuted uniformly. In particular \(B_0\mathbf1=p_{s-1}\).

Balancing arrivals, internal moves and completions gives, for \(\Pi(w)=\sum_{n\ge s}\pi_n w^{n-s}\),
\begin{equation}
 \Pi(w)\left[\lambda(1-w)I-J-w^{-1}K\right]
   =\lambda B_0-w^{-1}\pi_s K .                               \label{resolvent}
\end{equation}
The inverse exists as a rational matrix, since for large \(w\) the bracket is asymptotic to \(-\lambda w I\). Thus \(\Pi\) is rational, vanishes at infinity, and any poles on or inside the unit circle are removable by summability. With \(h\) a column of conditional reward values after a departure,
\[
 f_n=\frac{\pi_{n+1}Kh}{\pi_{n+1}K\mathbf1},\qquad
 \pi_{n+1}K\mathbf1=\lambda p_n.
\]
For the mean use \(h=(-J)^{-1}\mathbf1\), obtained by integrating the no-completion probabilities \(e^{Jt}\mathbf1\). For survival at \(t\) use that probability column itself.

\subsection{The product law in phase coordinates}
The one-server row in the asymptotic product of Neuts and Takahashi \cite{N} has a direct expression in the present normalization.

\begin{proposition}\label{bridge}
For finite phase-type service the scalar generating function \(\Pi(w)\mathbf1\) has radius \(R\) and a pole at \(R\). With
\[
 v=\frac{\theta}{R-1}\alpha(-T-\theta I)^{-1},
\]
the row \(v^{\otimes s}\) annihilates the bracket in \eqref{resolvent} at \(R\) on the left, and \(v e^{Tx}\mathbf1=B(x)\).
\end{proposition}
\begin{proof}
The phase-type transform is rational and diverges at its positive abscissa of convergence. Indeed it is the power series at zero with nonnegative coefficients \(\E S^j/j!\). A power series with nonnegative coefficients and finite radius \(r\) is singular at \(r\). Otherwise its Taylor series about a point just below \(r\) would converge past \(r\), and summing the nonnegative binomial expansions there contradicts the radius. Rationality makes the singularity a pole. The radius is positive by a uniform positive chance of absorption in a fixed time from every phase, and finite by the initial holding time. Thus \(M(\theta)=R\) is an interior root. Reachability implies that the exponential moment at any slightly larger rate is finite from every phase, by conditioning on being there at a fixed time. This gives the uniform residual moment in Corollary~\ref{interior}. Proposition~\ref{ratio} gives the radius of the level series, and the same nonnegativity argument gives its pole.

Integrating \(e^{(T+\theta I)t}\) gives \(v\mathbf1=1\) and \(vb=\theta R/(R-1)\). Thus \(v(T+zb\alpha)=-\theta v\), and addition over the \(s\) coordinates cancels \(\lambda(1-R)\). Finally
\[
 ve^{Tx}b=\frac{\theta}{R-1}\int_0^\infty e^{\theta u} f(x+u)\,du=g(x)
\]
by \eqref{g}. Weighting this product by a completion leaves the other \(s-1\) factors unchanged.
\end{proof}

\subsection{A sign test for scalar observations}
For a fixed survival threshold or mean, cancellation can be handled before ordering the poles. The resulting sequence is a real linear recurrence. Bell and Gerhold \cite[Theorem~2]{BG} give a stronger positive-density conclusion when there is no positive dominant root. We give the short argument for the sign test used here.

\begin{proposition}[First differences]\label{signs}
Write \(A_k,B_k\) for numerator and denominator, \(k=n+1-s\). Partial fractions give finite sums of polynomial multiples of \(r^k\), with \(|r|<1\). Form
\[
 \Delta_k=A_{k+1}B_k-A_k B_{k+1}.
\]
Group equal bases and discard zero polynomials. If nothing remains the reward is constant. Otherwise retain the largest modulus, and within it the largest polynomial degree. Divide by that modulus to power \(k\) and by \(k\) to that degree. The result is
\[
 c+\sum_{\zeta\ne 1} c_\zeta\zeta^k+o(1),\qquad |\zeta|=1.
\]
The bases here are distinct and conjugates are paired. If only the constant remains, its sign is eventually the sign of \(f_{n+1}-f_n\). If the constant is absent, the differences have both signs infinitely often. More generally a constant strictly larger in modulus than the sum of the other coefficient moduli decides the eventual sign.
\end{proposition}
\begin{proof}
Partial fractions of \eqref{resolvent} give the expansion since the generating row vanishes at infinity and all its poles lie outside the closed unit disk. The quantity \(\Delta_k\) has the desired sign since \(B_k>0\). When \(c=0\), the leading real sum has Ces\`aro mean zero and mean square \(\sum|c_\zeta|^2>0\), by summing geometric series. A bounded real sequence with these two properties has infinitely many terms bounded away from zero on either side. Otherwise one part would have mean tending to zero, hence so would the other part and the mean square. The error cannot change this conclusion.
\end{proof}

With the expansion and exact comparisons given, strict dominance yields a finite test for global monotonicity of the specified scalar reward. Divide the sum of absolute values of all lower terms by the same normalization. Each term tends to zero and is decreasing once its power of \(k\) is nonpositive or \(k\) exceeds the positive power divided by minus the logarithm of its relative base modulus. Once the sum is below the dominance margin, only earlier indices need testing. Mixed ties without a strict margin are not decided by this rule. For simple modes with weights \(w_i\), rates \(r_i\) and scalar values \(\delta_i\), it reduces to the identity
\begin{equation}
 f_n=\frac{\sum_i w_i r_i^k \delta_i}{\sum_i w_i r_i^k}
 \quad\Longrightarrow\quad
 \Delta_k=\sum_{i<j}w_iw_j(r_i-r_j)(\delta_i-\delta_j)(r_i r_j)^k.        \label{cross}
\end{equation}
The second formula uses the displayed numerator and denominator directly. A stochastic comparison needs the sign for every survival threshold. In the next section they all reduce to one scalar.

\section{Two service phases and two servers}\label{tworate}
With two phases the conditional distribution of the surviving job has one free parameter. This makes a scalar sign test sufficient for stochastic order.

\begin{theorem}[Two rates and two stages]\label{twoorder}
Let \(s=2\). Each job chooses an exponential of rate \(u\) with probability \(p\), and rate \(v\) otherwise, \(0<u<v,\ 0<p<1\). This is a strictly decreasing hazard, since its derivative is minus the conditional variance of the rates. Set
\[
 A=pu+(1-p)v,\quad S_0=u+v,\quad P=uv,\quad C=S_0-A .
\]
At any stable arrival rate, let \(x<y\) be the two roots and \(r\) the smaller positive root, respectively, of
\begin{equation}
 X^2-(S_0+\lambda/2)X+P+A\lambda/2=0,\qquad
 A r^2-(S_0+\lambda)r+\lambda=0.                                \label{quad}
\end{equation}
Then
\begin{equation}\label{crit}
 D_n\st D_{n+1}\ \text{for every }n\ge2
 \quad\Longleftrightarrow\quad \frac{2P}{S_0-Ar}\ge x.
\end{equation}
If the inequality fails, the gaps eventually decrease strictly in stochastic order, with at most one change of direction. For two-stage Erlang services, \(D_{n+1}\st D_n\) strictly at every \(n\ge2\) and every stable load.
\end{theorem}

\subsection{One number describes the surviving job}

We derive both results at once. For Erlang-2 change time units to make the stage rate one and set \(A=0,\ S_0=2,\ P=1,\ C=2\). Use the linear root in the second equation of \eqref{quad}. In either model, the two-dimensional transient generator has trace \(-S_0\), determinant \(P\), and \(\alpha b=A\). Write \(v_q\) for the unique, possibly signed, row with \(v_q\mathbf1=1\) and \(v_q b=q\). The columns \(\mathbf1,b\) are independent. By \(T^2+S_0T+PI=0\), \(T b=P\mathbf1-S_0 b\). For \(0<\tau<1\),
\[
 v_q(T+\tau b\alpha)=-(1-\tau)qv_q
 \quad\Longleftrightarrow\quad (1-\tau)q^2-(S_0-A\tau)q+P=0.
\]
Indeed, applying both sides to \(\mathbf1\) gives the same sum and applying them to \(b\) gives the quadratic. A symmetric product of two such rows with parameters \(q,t\) solves the busy-level equations with factor \(\tau\) if \(q+t=\lambda/\tau\), by \eqref{resolvent} or direct substitution. There are three choices. For equal parameters they are \(x,x\) and \(y,y\). For distinct parameters take the roots of the last equation at \(\tau=r\), using their sum. After a departure the surviving companion has signed row
\((qv_t+tv_q)/(q+t)\), hence initial completion rate \(2qt/(q+t)\). In particular the three rates and companion parameters are
\[
 (r_0,r_1,r_2)=\left(\frac{\lambda}{2x},r,\frac{\lambda}{2y}\right),\qquad
 (B_0',B_1',B_2')=\left(x,\frac{2P}{S_0-Ar},y\right).
\]
For an actual companion of rate parameter \(q\), its survival is affine and strictly decreasing in \(q\) at every time \(t>0\). For the mixture, it is the combination of the two exponentials with slow weight \((v-q)/(v-u)\). For Erlang-2 it is \(e^{-t}(1+(1-q)t)\). Multiply by fresh service survival for the gap. Thus one scalar controls every threshold.

\subsection{What the boundary supplies}
\begin{lemma}\label{modes}
Set \(D=P-AC,\ M=\lambda/(2r)\), \(Q=(4M+Ar)/(2+r)\). Define the weights
\begin{align}
 w_0&=\frac{(y-M)(Q-x)}{(x-A)^2},&
 w_1&=-\frac{(1-r)(y-x)(Q-M)}{D},&
 w_2&=\frac{(M-x)(Q-y)}{(y-A)^2}.                              \label{weights}
\end{align}
Then the actual companion parameter at level \(n\ge2\) is
\begin{equation}
 q_n=\frac{\sum_i w_i r_i^{n-1}B_i'}{\sum_i w_i r_i^{n-1}}.      \label{comp}
\end{equation}
\end{lemma}
\begin{proof}
The second polynomial in \eqref{quad} changes sign between zero and one. For the first polynomial \(f\), substitution using \(S_0=2M(1-r)+Ar\) gives
\[
 f(M)=P-M^2(1-r)<0,\qquad
 f(Q)=P+\frac{r^2(2M-A)(A(1+r)+2M)}{(2+r)^2}>0 .
\]
The first strict sign follows because \(-4(1-r)f(M)\) is the positive discriminant of the single-clock equation at \(r\). For the mixture this discriminant is the square of the difference of diagonal entries plus four times the positive product of the off-diagonal entries in \(T+rb\alpha\). For Erlang it is \(4r>0\). Also \(2M=A+C/(1-r)>A\), \(Q>M\), and \(f(\lambda/2)=P-\lambda C/2>0\) by stability. Hence \(\lambda/2<x<M<y<Q\), and \(1>r_0>r_1>r_2>0\). Finally \(D=(x-A)(y-A)\) is negative for the genuine mixture and positive for Erlang-2.

Write \(P_i\) for the three symmetric rows above, normalized to sum to one. Seek a stationary row \(\sum w_i r_i^{n-1}P_i\) for \(n\ge2\). Its formal continuation at level one must equal the symmetric product of an actual level-one row \(l\) with \(\alpha\), by balance at two. In the basis of columns \(\mathbf1,b-A\mathbf1\) this has a single constraint, the vanishing of the component with both columns centered. For each mode put \(L_i=q+t,\ U_i=qt\). We need
\[
 \sum_i w_i E_i=0,\qquad E_i=U_i-A L_i+A^2.
\]
The remaining components give \(l\mathbf1=\sum w_i,\ lb=\sum w_i(L_i-A)\). Take mass \(lb/\lambda\) at zero. Balance at one tested on \(\mathbf1\) is automatic since \(r_i L_i=\lambda\). Tested on \(b\) it becomes
\[
 \sum_i w_i F_i=0,\qquad F_i=(\lambda+C)(L_i-A)-P-2r_i U_i .
\]
These are two equations in three weights. Here \(E_0=(x-A)^2,\ E_1=D/(1-r),\ E_2=(y-A)^2\). Put \(f_i=F_i/E_i\). For a pure parameter \(X=x,y\) the ratio is \((X+C+\lambda/2)/(X-A)\), and \(D f_1=(\lambda+C)C-P(1+r)\). Subtracting gives
\[
 D(f_0-f_1)=(M-x)(2+r)(Q-y),\qquad
 D(f_2-f_1)=-(y-M)(2+r)(Q-x).
\]
The vector \((w_iE_i)_{i=0}^2\) must be orthogonal to both \((1,1,1)\) and \((f_0,f_1,f_2)\). Taking their cross product and removing a common factor gives \eqref{weights}. The resulting summable invariant row is unique up to scale. Indeed any difference with the true row adjusted to vanish at zero is invariant on nonempty states for the chain killed at zero, after sampling at a common Poisson rate above all exit rates. Iteration bounds its total variation by its absolute initial mass integrated against survival to that step, tending to zero by emptying. The constructed row is nonzero because \(w_0>0\) and \(r_0\) dominates. Weighting its level \(n+1\) terms by completion rate \(L_i=\lambda/r_i\) proves \eqref{comp}.
\end{proof}

\subsection{Stochastic order at every level}
\begin{proof}[Proof of Theorem~\ref{twoorder}]
For the mixture all weights in Lemma~\ref{modes} are positive. The mixed companion parameter is the harmonic mean of two distinct positive numbers with arithmetic mean \(M\), so \(B_1'<M<y\). If \(x\le B_1'\), \eqref{cross} makes \(q_n\) strictly decreasing. Otherwise only the \(01\) term is positive, and its base is the largest. After division by that base to power \(n-1\), the sum increases to a positive number. This proves \eqref{crit}, including the at-most-one reversal assertion.

For Erlang-2, \(x<1=B_1'<y\) and \(w_1<0\). Set \(t=y-1\), so \(0<t<1\), \(x=1/(1+t)\), \(\lambda=2t^2/(1+t)\) and \(r_0=t^2,\ r_1=t^2/(1+t+t^2),\ r_2=t^2/(1+t)^2\). Let \(U,V,W\) be the absolute coefficients of pairs \(01,02,12\) in \eqref{cross} for the companion parameter. Their signs are \(+,-,+\). The sign to check is that of
\[
 U(r_1/r_2)^k+W(r_1/r_0)^k-V,\qquad k=n-1 .
\]
It is positive at \(k=0\) and increasing. Substitution of \eqref{weights} gives
\begin{align*}
 U+W-V&=\frac{16t^8(t+2)^2(t^2+t+1)^2}{(1+t)^5(3t^2+2t+2)^2},\\
 \frac WU&=\frac{t^4+3t^2+2t+2}{(1+t)^5(4t^4+8t^3+9t^2+6t+2)}
 <\frac1{1+t}=\frac{r_1/r_2-1}{1-r_1/r_0}.
\end{align*}
The strict inequality follows by clearing denominators and comparing coefficients. It makes the first forward difference positive, and subsequent differences only increase. Thus \(q_n\) increases and the gaps decrease stochastically.
\end{proof}

\begin{example}[A decreasing-hazard reversal]\label{H2}
For \(u=1/10,\ v=5,\ p=1/10,\ \lambda=3/10\), one gets \(0.23457<x<0.23458\) and \(0.20675<B_1'<0.20676\). These bounds alone disprove stochastic increase. For an exact location, set
\[
 H_s=p/(2u)+(1-p)/(u+v),\quad H_f=p/(u+v)+(1-p)/(2v).
\]
Then \(d_n=H_f+(v-q_n)(H_s-H_f)/(v-u)\). Enclosing the square roots in \eqref{quad} by adjacent multiples of \(10^{-42}\) and evaluating outwards gives

\begin{center}
\begin{tabular}{rcc}
\toprule
\(n\)&Lower bound for \(d_n\)&Strict upper bound\\
\midrule
6&0.660901933594&0.660901933595\\
7&0.660901953004&0.660901953005\\
8&0.660901947181&0.660901947182\\
9&0.660901946294&0.660901946295\\
\bottomrule
\end{tabular}
\end{center}

The unique peak is at 7, with strict stochastic decrease thereafter. The limiting mean lies between \(0.660901946186\) and \(0.660901946187\). In the control \(u=.5,\ v=2,\ p=.5,\ \lambda=.6\), \(x<.636<.894<B_1'\), giving strict stochastic increase throughout.
\end{example}
For the last row of Table~\ref{bias}, take \(q_n\to x\) in the formula for \(d_n\) in Example~\ref{H2}. For Erlang service with \(\ell\) stages, set \(u=1-\theta\). Equation~\eqref{root} becomes \(\ell u^\ell=\rho\sum_{i=0}^{\ell-1}u^i\) with \(0<u<1\). Expanding \(v\) in Proposition~\ref{bridge} gives probabilities proportional to \(1,u,\ldots,u^{\ell-1}\) for \(1,\ldots,\ell\) remaining stages of the companion. For independent rate-one Erlang clocks with \(i,j\) remaining stages let \(h(i,j)\) denote the mean time to the first finish. Conditioning on the next stage advance gives
\begin{equation}\label{minstage}
 h(i,j)=\tfrac12(1+h(i-1,j)+h(i,j-1)),\quad
 h(0,j)=h(i,0)=0,\qquad i,j\ge1 .
\end{equation}
Average \(h(\ell,j)\) with the preceding weights.

\section{Changes of direction for Erlang service}\label{erlang}
A complex conjugate pair in the stationary expansion can produce oscillation. To decide whether it does, we must compare the moduli of the poles, project the boundary row onto the relevant eigenspace and evaluate the gap on that space.

\begin{theorem}[Erlang services]\label{Erl}
For every fixed \(s\ge2\) and Erlang service with \(\ell\ge3\) rate-one stages, all sufficiently small \(\lambda>0\) give infinitely many differences \(d_{n+1}-d_n\) of each sign. There are also stable loads for which the differences are eventually strictly positive. An example is \(s=2,\ \ell=8,\ \lambda=1/10\). These services have strictly increasing hazard
\[
 h(t)=\frac{t^{\ell-1}/(\ell-1)!}{\sum_{j=0}^{\ell-1}t^j/j!},
\]
as is seen by dividing through by the numerator. The independent finite certificate in Appendix~\ref{cert} gives an explicit reversal for \(\ell=3\).
\end{theorem}

\subsection{A Fourier basis at every load}

Number the stages \(0,\ldots,\ell-1\), write \(b=\ell-1\) here, and put \(T=U-I\), where \(U\) has ones on the superdiagonal. The restart matrix \(V\) has its only one at \((b,0)\), and \(K=V^\oplus\). Set \(D=\lambda+s\). For \(r=w^{-1}\), the matrix in \eqref{resolvent} is
\[
 (D-\lambda w)I-(U+rV)^\oplus.
\]

For \(u_i^\ell=r\), the left row \(v(u_i)=(1,u_i^{-1},\ldots,u_i^{-b})\) and right column \(e(u_i)=(1,u_i,\ldots,u_i^b)^\top\) of \(U+rV\) have eigenvalue \(u_i\). The geometric sum formula gives \(v(u_i)e(u_j)=\ell\) for equal roots and zero otherwise. Their tensor products diagonalize the displayed matrix. The eigenvalues are sums of the one-coordinate eigenvalues, as in Ishikawa \cite[Theorem~2.1 and Section~3]{I}.

Choose an ordered tuple of \(\ell\)th roots of unity \(\xi_i\), let \(a_\xi=\sum_i\xi_i\), and put \(u_i=\xi_i u\). Possible poles outside the unit disk are given by
\[
 u^\ell(D-a_\xi u)=\lambda,\qquad r=u^\ell,\quad
 u=\left(\frac{\lambda}{D-a_\xi u}\right)^{1/\ell},
\]
where the last root has argument in \((-\pi/(2\ell),\pi/(2\ell))\). Every pole is represented this way by choosing the corresponding branch of \(u\), since \(\Re(D-a_\xi u)>0\).

Let \(u_0\in(0,1)\) be the first positive solution for \(a_\xi=s\). It exists since \(u^\ell(D-su)\) increases then decreases, equals \(\lambda\) at 1 and has negative derivative there by stability. A solution of modulus less than one must have modulus at most \(u_0\), by \(|D-a_\xi u|\ge D-s|u|\). On that closed disk the last map takes values in the disk and has derivative bounded by
\[
 \frac{s u_0}{\ell(D-s u_0)}<1,
\]
using the positive derivative at the first root. Iteration converges geometrically to the unique fixed point. Equality of moduli with \(u_0\) requires all \(\xi_i=1\). The contraction also makes each scalar pole simple. Even a coincident pole is simple in the resolvent, since the Fourier projectors vary analytically near each nonzero pole and the inverse is a sum of these projectors divided by their scalar eigenvalues.

Thus partial fractions give the expansion over multisets
\begin{equation}
 \pi_n=\sum_\xi c_\xi r_\xi^{\,n-s}P_\xi,\qquad
 P_\xi=\operatorname{Sym}\bigotimes_i v(u_i),\quad n\ge s,              \label{series}
\end{equation}
where \(\operatorname{Sym}\) averages over coordinate permutations. By \eqref{resolvent}, the coefficient is nonzero precisely when the following projection is nonzero for its ordered tuple,
\begin{equation}
 (\lambda B_0-r_\xi\pi_s K)\bigotimes_i e(u_i).                    \label{boundary}
\end{equation}

Indeed the scalar multiplier for an ordered tuple is the projection divided by \(\ell^s[-wD_\xi'(w)]\), evaluated at the pole, where \(D_\xi(w)=D-\lambda w-a_\xi w^{-1/\ell}\). Sum over permutations to obtain the multiset coefficient. For the leading pole, Proposition~\ref{bridge} ensures its presence since \(u_0^\ell=1/R\) and no other pole gives that radius. Its product row is positive, so its coefficient is positive by positivity of the probabilities.

\subsection{Why small arrival rates favor a complex pair}
\begin{lemma}\label{low}
For fixed \(s\ge2\) and \(\ell\ge3\), at sufficiently small positive arrival rates the second largest modulus of the rates \(r_\xi\) belongs to just one nonreal conjugate pair. All coefficients in \eqref{series} are then nonzero.
\end{lemma}
\begin{proof}
Let \(t=(\lambda/D)^{1/\ell}\). Expanding the fixed point once gives
\[
 u=t+O(t^2),\qquad r_\xi=t^\ell(1+a_\xi t/s+O(t^2)).
\]
After the leading multiset of all ones, the largest modulus comes from replacing just one entry by \(\exp(\pm2\pi i/\ell)\). These are the two ways to lose the least possible positive amount in the real part of the sum. They give a nonreal conjugate pair \(r_1,\bar r_1\).

We check \eqref{boundary}. For each fixed \(k\le s\), \(p_k=O(\lambda^k)\), and at level \(s-1\) the all-zero tuple has probability at least \(c\lambda^{s-1}\). For the latter, the expected number busy is \(\lambda\ell\) by counting service time per arrival. Starting empty, require exactly \(s-1\) arrivals in one unit and all first stages longer than one.

For the upper bound compare any busy period to a serial queue with identical work and input. While nonempty the original system works at rate at least one. The serial busy period has mean \(\ell/(1-\lambda\ell)\) for small \(\lambda\), by summing generations of arrivals during services, each job producing \(\lambda\ell\) children on average. For \(k\ge2\), predraw the first \(k-1\) services, with total \(\tau\), and let \(Y\) count subsequent arrivals by time \(\tau\). A serial busy period containing at least \(k\) jobs lasts through \(\tau\), with \(Y\ge k-1\), and has at most \(Y\) jobs then remaining with unused durations. Its expected length counted only on this event is bounded by
\[
 \E\big[\ind_{\{Y\ge k-1\}}(\tau+Y\ell/(1-\lambda\ell))\big]=O(\lambda^{k-1}).
\]
Both the indicator and its product with \(Y\) are bounded by the falling factorial of order \(k-1\), of conditional mean \((\lambda\tau)^{k-1}\). Busy periods start at rate at most \(\lambda\). This proves the bound, with \(k=1\) immediate from busy time.

In \eqref{boundary} the all-zero contribution of the first term is at least \(c\lambda^s\), all its other entries cost an additional \(O(t)\), and the second term is \(O(\lambda^{s+1})\). Thus no coefficient vanishes at sufficiently small positive load.
\end{proof}

\subsection{Why the gap retains the oscillation}
\begin{proof}[Proof of the first assertion of Theorem~\ref{Erl}]
Let \(t=(\lambda/D)^{1/\ell}\). By Lemma~\ref{low} it remains to test the first nonreal mode against the gap. Write \(h\) for the column of expected times to the next completion from the respective stage tuples when all servers are busy. Memorylessness gives
\[
 d_n=\frac{\pi_{n+1}K h}{\pi_{n+1}K\mathbf 1}.
\]
Let \(H_0\) be the entry of \(h\) for one fresh job and \(s-1\) jobs in stage \(b\). Let \(H_1\) be the entry with one of those \(s-1\) jobs instead in stage \(b-1\). Then \(H_1>H_0\), since adding an independent stage increases the minimum with positive probability.

For one mode put \(\delta_\xi=P_\xi Kh/(P_\xi K\mathbf 1)\). Multiply both numerator and denominator by \(\prod_i u_i^b\). A tuple now has weight \(\prod_i u_i^{b-j_i}\) before symmetrization, which does not affect the quotient since its two test columns are symmetric. The all-final tuple has \(s\) choices of completing server. The tuple with coordinate \(i\) one stage earlier has \(s-1\) choices and weight \(u_i\). All other terms are \(O(t^2)\). Therefore
\[
 \delta_\xi=\frac{sH_0+(s-1)H_1\sum_i u_i+O(t^2)}{s+(s-1)\sum_i u_i+O(t^2)}
 =H_0+\frac{s-1}{s}(H_1-H_0)t a_\xi+O(t^2).
\]
In particular the first nonreal mode has a different quotient \(\delta_1\) from the leading quotient \(\delta_0\), and neither denominator vanishes.

Fix a sufficiently small positive \(\lambda\) and put \(w=r_1/r_0\). Dividing \eqref{series} in the gap quotient by its leading power gives, with \(k=n+1-s\),
\[
 d_{n+1}-d_n=2\Re\big(C(w-1)w^k\big)+o(|w|^k),\qquad
 C=\frac{c_1 P_1K\mathbf 1}{c_0 P_0K\mathbf 1}(\delta_1-\delta_0)\ne0.
\]

Here subscripts 0 and 1 denote the leading and first nonreal modes. All other rates except the conjugate have strictly smaller modulus than \(|r_1|\). After division by \(|w|^k\) the leading sinusoid has no constant term, so the argument of Proposition~\ref{signs} gives infinitely many differences of each sign.
\end{proof}

\subsection{A real correction overtakes the complex pair}
\begin{proof}[Proof of the second assertion of Theorem~\ref{Erl}]
Use \(s=2,\ \ell=8,\ \lambda=.1,\ D=2.1,\ \omega=e^{\pi i/4}\). By endpoint substitution the positive fixed points for sums \(2,\sqrt2\) satisfy
\[
 .831<u_0<.832,\qquad .745<v<.746 .
\]
The latter corresponds to \(\{\omega,\bar\omega\}\). We show it gives the unique second modulus, with a positive coefficient and a gap quotient below zero. A quotient of a signed spectral term need not be a possible mean.

We first order the poles. Let \(u=y e^{i\phi}\) with \(|\phi|<\pi/16\) be another fixed point for sum \(a_\xi\). If \(|a_\xi|\le\sqrt2\), comparison with the positive equation gives \(y\le v\), with equality only for sum \(\sqrt2\). For larger sums in modulus the roots are equal or adjacent. By conjugation assume the sum is in the upper half-plane. The argument \(\phi\) is nonnegative by iteration of the fixed point, since the largest possible argument below \(\pi\) is \(7\pi/8\), and a negative real sum gives a real fixed point. Consequently \(\Re(a_\xi e^{i\phi})\le\Re a_\xi\). Except for \(2\) and \(1+\omega\), the real part is at most \(\sqrt2\), with strict modulus comparison since equality in the real-part bound on \(|D-a_\xi u|\) would require a real product.

For \(a_\xi=1+\omega\), suppose \(y\ge v\). If \(\phi\le.065\), then \(\Re(a_\xi e^{i\phi})>1.65,\ \Im(a_\xi e^{i\phi})>.707\), so
\[
 \tan(8\phi)>\frac{.707\cdot.745}{2.1-1.65\cdot.745}>.58>\tan(.52),
\]
a contradiction. Hence \(\Re(a_\xi e^{i\phi})<1.658\). The elementary bounds here follow from the alternating Taylor series for sine and cosine. Now
\[
 \lambda^2=y^{16}|D-a_\xi u|^2 >
 y^{16}(D^2-2D\cdot1.658\,y+3.414\,y^2)>.01 .
\]
The bounding polynomial is increasing on the positive axis, since the quadratic left after differentiating and removing \(y^{15}\) has negative discriminant and positive leading coefficient. Evaluate it at \(.745\). This contradiction completes the ordering.

We next determine the sign of the boundary projection. Put \(q=v\omega,\ r=v^8\), and write \(l_j\) for the level-one mass at stage \(j=0,\ldots,7\). The incoming companion row from level two is
\(\gamma=(1+\lambda)l-lU-\lambda p_0 e_0^\top\), with \(e_0^\top\) the unit row at stage zero and \(l_7=\lambda p_0\). Thus \(B_0\) appends a fresh job to \(l\), and \(\pi_2K\) appends one to \(\gamma\), symmetrically. Using \(\lambda=r(D-q-\bar q)\), the projection \eqref{boundary} divided by \(r l_7\) is
\[
 1-r+\sum_{j=0}^7 c_j\,l_j/l_7,\qquad
 c_j=\Re((1-\bar q)q^j).
\]
Since \(\gamma\ge0\), \((1.1)^{-j-1}\le l_j/l_7\le(1.1)^{7-j}\) for \(j<7\). The lower bound at \(j=0\) uses the arrivals to empty. Using \(.745<v<.746\) gives the coordinatewise bounds
\[
 (c_0,\ldots,c_7)\ \ge\ (.472,-.030,-.295,-.295,-.147,.008,.090,.090),
\]
where for the two closest cancellations we use \(c_4=-v^4(1-v/\sqrt2)\) and \(c_5=v^5(v-1/\sqrt2)\). Substituting the appropriate endpoint according to sign gives a strictly positive result. The factor \(-wD_\xi'(w)\) is positive at the real pole by the fixed-point derivative bound. Thus its coefficient is positive.

It remains to evaluate the gap. For \(j=0,\ldots,7\) let \(b_j=v^j\cos(j\pi/4)\). The companion has signed weights proportional to \(b_j\) on \(j+1\) remaining stages, by multiplying the two product rows by \(v^{14}\) before applying \(K\). Its gap quotient is
\[
 \frac{\sum_{j=0}^7 b_j h(8,j+1)}{\sum_{j=0}^7 b_j}<0 .
\]
Here \(h\) is given by \eqref{minstage}. Inserting the same bounds on \(v\) term by term places the denominator in \((.850,.856)\) and the numerator in \((-.801,-.775)\). The common factor removed in their ratio, \(2v^{-14}\), is positive. The companion program checks the sign with rational intervals. The leading quotient is positive. Thus \(d_n\) has a strictly negative first correction proportional to \((v/u_0)^{8(n-1)}\) with a smaller-order remainder. Its successive differences are eventually strictly positive. The strict inequalities persist locally. Indeed the fixed points depend continuously on \(\lambda\) by contraction, and the bounds on \(l_j/l_7\) use only \(1+\lambda\).
\end{proof}

\section{Questions raised by the limits}\label{questions}

Theorem~\ref{bandthm} uses \(\load>1\) to build a queue with one server still working. For \(0<\load\le1\), does DFR with vanishing hazard imply convergence of \(d_n\)? Even for power tails outside the range of Theorem~\ref{powerthm}, which active counts can occur under exact-level conditioning?

For Erlang services, the second largest modulus changes its character in the example of Theorem~\ref{Erl}. For which pairs \((s,\ell)\) do infinitely many reversals persist throughout the stable load interval? A classification must account for the boundary projection \eqref{boundary} and possible equality of the observed quotients.

\appendix
\makeatletter
\renewcommand{\@seccntformat}[1]{\ifcsname prefix@#1\endcsname\csname prefix@#1\endcsname\fi\csname the#1\endcsname\quad}
\def\prefix@section{Appendix~}
\makeatother
\section{Regeneration and the law of large numbers}\label{appA}
\subsection{Stationary workloads}

We use the ordered workload recursion of Kiefer and Wolfowitz \cite{KW}. Take independent and identically distributed positive durations of finite mean with \(\load=\lambda m<s\). In the sorted workload description a coordinate is the future work already assigned to that server under first-come, first-served scheduling, in time units. At an arrival, adding its duration to the least coordinate implements precisely that discipline. The sum decreases at the number of busy servers between arrivals. Ordering is preserved under the common-input coupling by monotonicity of sorting and of taking positive parts.

Sample this vector every \(T\) units. If its largest initial coordinate is at least \(T\), that server stays busy throughout. The busy time of the other \(k=s-1\) servers is at least that of an initially empty \(k\)-server system fed by the same arrivals with services \(S\wedge B\). Indeed until the first assignment to the designated long server use monotonicity on the other coordinates. At such an assignment all coordinates already have work to the end of the block. This comparison uses \(k\ge1\).

Choose \(B\) with \(\lambda\E(S\wedge B)\le k\) and \(1+\lambda\E(S\wedge B)>\load\), possible by continuity and \(\load<s\). For the bounded system the difference of largest and smallest workload stays at most \(B\). Thus whenever its work exceeds \(kB\), all \(k\) servers are busy. With \(Z(t)\) the arriving truncated work, its final work is bounded by
\[
 kB+B+\sup_{0\le u\le T}\{Z(T)-Z(u)-k(T-u)\}.
\]
Use the last crossing above \(kB\), allowing one jump of size at most \(B\). The supremum has the same law as the running supremum of \(Z(t)-kt\) up to \(T\) by reversing the input increments. Divided by \(T\) it tends to zero almost surely in that representation by the law of large numbers. Its expectation divided by \(T\) also vanishes, since \(Z(T)/T\) has bounded second moments for \(T\ge1\).

Consequently the original expected change in total work in a block is at most
\((\load-1-\lambda\E(S\wedge B))T+o(T)\) outside the box of largest coordinate below \(T\). Fix \(T\) making this at most \(-c<0\). Summing the expected drift up to the first entry or block \(n\), whichever comes first, bounds expected entry time in blocks by initial total work divided by \(c\). From the box an arrival-free block, of probability \(e^{-\lambda T}\), empties the system. The expected work at the end of a trial block is bounded by \(sT+\load T\). Repetition gives finite expected time to empty from any finite starting work, and finite mean cycles from empty through the next busy period and back.

Normalize expected occupation over one cycle by its mean duration. This is stationary, since a fixed time shift removes an initial segment and adds a segment beyond the cycle with identical expected occupation by regeneration. Equivalently use the transition law from the state at each time inside the cycle before integrating. The common-input construction from past empty epochs then gives the coupling of Appendix~\ref{appC}.

In particular the stationary empty probability is positive. Empty epochs occur arbitrarily far in the past almost surely. Indeed the probability of no empty epoch in the preceding \(t\) units equals that in the next \(t\) units, which tends to zero by the finite-work argument.

\subsection{A strong law with only a first moment}

Let \(X_i\) be independent copies of an integrable nonnegative variable \(X\). Set \(Y_i=X_i\ind_{\{X_i\le i\}}\). Since \(\sum_i\PP(X>i)\le\E X\), the probability of any truncation after index \(k\) tends to zero. Also
\[
 \sum_{i\ge1}\frac{\operatorname{Var}(Y_i)}{i^2}
 \ \le\ \E\!\left[X^2\sum_{i\ge1,\ i\ge X}i^{-2}\right]\le 2\E X .
\]
For \(Z_i=(Y_i-\E Y_i)/i\), the probability that a partial sum starting at \(k\) reaches absolute value \(u\) by index \(l\) is at most \(\sum_{i=k}^l\E Z_i^2/u^2\). Indeed, partition by the first crossing and use independence and zero mean of the subsequent sum to bound the final second moment below by \(u^2\) times the crossing probability. Choose starting indices with variance tails below \(2^{-3j}\) and \(u=2^{-j}\). The probabilities are summable, so the series converges almost surely by the Cauchy criterion. Subtracting the Ces\`aro average of partial sums \(0,\ldots,n-1\) from sum \(n\) gives \(n^{-1}\sum_{i\le n}(Y_i-\E Y_i)\to0\). Since \(\E Y_i\to\E X\) and only finitely many terms are changed, \(n^{-1}\sum_{i\le n}X_i\to\E X\). For Poisson counts apply this to increments on unit intervals and bracket noninteger times.

For a renewal count \(C_0(t)\), bracket \(t\) by the two consecutive partial sums at \(C_0(t)\) and \(C_0(t)+1\). This gives \(C_0(t)/t\to1/m\). For a bounded reward per interval, apply the same law to completed rewards and bound the last incomplete one by its supremum.

\section{Exact levels for power tails}\label{appB}
Assume the hypotheses of Theorem~\ref{powerthm}. Write \(f\lesssim g\) for \(f\le Cg\) with a fixed constant. Iteration of the doubling bound in \eqref{power} and monotonicity show that \(\sbar(cn)\) is comparable to \(\sbar(n)\) for fixed \(c>0\), and \(\sbar(n)\gtrsim n^{-q}\) for some finite \(q\).

\subsection{Occupation in an overloaded queue}
Hold one or two jobs in service forever. The remaining \(k=s-1\) or \(s-2\) servers form an overloaded queue, allowing \(k=0\). Write \(Y(t)\) for its level, excluding the jobs held in service. We specify the initial numbers and first residuals but leave all waiting durations unrevealed.
\begin{lemma}\label{occL}
Uniformly over these initial states and target levels \(l\),
\begin{equation}
 \sup_{j,l,\ \mathrm{initial\ state}}\E_j\int_0^\infty \ind_{\{Y(t)=l\}}\,dt<\infty .  \label{occ}
\end{equation}

There are also nonnegative functions \(g_K(d)\), \(d=0,1,\ldots\), with \(\sum_{d\ge0}g_K(d)\to0\) as \(K\to\infty\), such that
\begin{equation}
 \int_K^\infty \sbar(t)\PP_j(Y(t)=l)\,dt\le g_K(|j-l|).       \label{sum}
\end{equation}
\end{lemma}
\begin{proof}
From level \(j\) we have
\[
 Y(t)\ge j + A(t)-k-\sum_{i=1}^k C_{0,i}(t).
\]

Indeed each server has at most one initial completion plus a fresh saturated count. The increment on the right tends to infinity almost surely. On a unit grid, at every visit to a given level there is a fixed positive chance never to visit it again. To verify uniformity, require many arrivals during the next unit and require the all-time infimum for times \(t\ge1\) of \(A(t)-A(1)-k-\sum_i C_{0,i}(t)\) to exceed the negative of that number plus one. The infimum is finite almost surely and independent of \(A(1)\). Thus visits are bounded by a geometric tail. Integrating over grid offsets proves \eqref{occ}.

For \(d=|j-l|\), split at \(c d\) with a small fixed \(c>0\). The later part is bounded by a constant times \(\sbar(\max(K,cd))\) by \eqref{occ}. An earlier hit requires \(d\) arrivals or completions within \(cd\), with probability at most \(C e^{-c' d}\). This follows from exponential Markov bounds for the Poisson input and for fresh counts as in Lemma~\ref{locallemma}, allowing \(k\) initial completions. Add \(Ccd e^{-c'd}\ind_{\{cd>K\}}\) to the bound. Both series tend to zero by integrability.
\end{proof}

\subsection{The cost of visiting one exact level}
\begin{lemma}\label{points}
We have \(p_n\asymp\sbar(n)\).
\end{lemma}
\begin{proof}
For the lower bound, take arrivals to an empty system, of intensity \(\lambda p_0\). Require service longer than \(Cn+1\) for a large fixed \(C\). With probability tending to one the other queue reaches level \(n-1\) by \(Cn\), by the positive drift bound. From the first such hit, no arrivals for one unit and no competing completion have probability at least \(e^{-\lambda}\sbar(1)^{s-1}\) by decreasing hazard. These occupied intervals belong to disjoint busy periods. This gives \(p_n\gtrsim\sbar(n)\).

For the upper bound, count excursions into \(N\ge s\) that reach \(n\). Their rate is \(O(\sbar(n))\). We give the details since a tail probability alone would not give this local estimate.

Fix a small constant \(c>0\), to be chosen below. A service longer than \(cn\) begins at rate \(\lambda\sbar(cn)\). It intersects a bounded expected number of excursions, uniformly in its duration and starting state. Indeed after the initial excursion each entry during it requires an arrival to the other queue at level \(s-2\), and \eqref{occ} applies. This accounts also for a long service already in progress at entry.

For the remaining excursions all jobs encountered through the first hit have duration at most \(cn\). Starting at level \(s\), compare with \(s\) saturated clocks having first residual \(cn\) and subsequent draws \(S\wedge cn\). On any such path up to the hit, these clocks complete no more jobs than the originals, using the same future draws. The upper process \(Z(t)=s+A(t)-\sum_i C_i(t)\) must therefore reach \(n\).

Choose \(m<b<s/\lambda\), put \(u=L\log n/n,\ r=e^{bu}\), choose \(L\) large, then \(c\) small enough that \(Lc<\eta/2\) and \(L(b-sc)>q+s+2\). Then
\[
 \E e^{u(S\wedge cn)}=1+u\int_0^{cn} e^{ut}\sbar(t)\,dt=1+mu+o(u).
\]
Split the integral at \(\sqrt n\), bounding the second part by \(O(n^{Lc-\eta/2})\). Estimate \eqref{discount} with the specified first delay gives \(\E r^{-C_i(t)}\lesssim u^{-1}e^{u(cn-t)}\). Since \(Z\) rises only by arrivals, its chance of reaching \(n\) is at most
\[
 \lambda\int_0^\infty\PP(Z(t)\ge n-1)\,dt
 \ \lesssim\ u^{-s-1}\exp\{-bu(n-1-s)+sucn\}
 =o(\sbar(n)).
\]
Here \(su-\lambda(r-1)\) is bounded below by a positive multiple of \(u\). Entry intensity is at most \(\lambda\), proving the rate bound.

Once an excursion hits \(n\), the expected time at \(n\) with every age at most a fixed \(K\) is bounded by a constant depending on \(K\). Again sample on a unit grid, starting from that hit and integrating over offsets. At any such visit, require an arrival-free unit and enough short services on every clock to drop at least \(M\) levels or exit the excursion. There is a uniform positive chance, since each first residual is stochastically bounded above by \(X_K\), which has positive probability in any interval \((0,\epsilon)\). If still in the excursion, all ages can be required to be at most one by demanding a first completion on each server. Starting from these ages, saturated net input with initial residuals \(X_1\) has negative drift and an almost surely finite supremum. Choose \(M\) so the chance of regaining \(M\) levels is below \(1/2\). This bounds the grid visits geometrically until exit.

By Theorem~\ref{mixthm}, every subsequential age mixture gives probability at least \(\load-s+1>0\) to the all-active component, since \(\E J=\load\). For any fixed \(K>0\), a positive fraction of level-\(n\) time therefore has all ages at most \(K\), uniformly for large \(n\). Multiplying the excursion rate by the occupation bound proves \(p_n\lesssim\sbar(n)\).
\end{proof}

\subsection{Excluding two old jobs}
\begin{proof}[Proof of Theorem~\ref{powerthm}]
First consider an overloaded queue with \(s-1\) servers started at a fixed state. The expected time at any one level with some age above \(K\) tends to zero as \(K\to\infty\), uniformly over target levels. For initially present services with specified residuals their contribution vanishes once \(K\) exceeds all initial ages plus residuals. For subsequent starts, the expected number of starts at each level is uniformly bounded. Immediate starts are bounded by input rate times occupation at the preceding level, and starts at departures are bounded by upcrossings of the same edge plus one. During each such service the other \(s-2\) servers form the second overloaded queue. Apply \eqref{sum} with level reduced by one and sum over starting levels. This proves the assertion, always dominated by \eqref{occ}.

Now tag each service start in the original queue at level \(j\) just after it starts. Its intensity is at most \(\lambda(p_{j-1}+p_j)\). Its duration is independent of the other state. Holding the tag in service reduces the other queue to initial level \(j-1\) and target level \(n-1\). Count level-\(n\) times when it is older than \(K\) and at least one other job is also older than \(K\).
For tag age \(t<cn\), take \(c\) sufficiently small. Starts with \(j<n/2\) require an exponentially unlikely number of arrivals. For \(j\ge n/2\) the intensity per level is \(O(\sbar(n))\). Ignore the other age, apply \eqref{sum} and sum over \(j\). This costs at most \(o_K(1)\sbar(n)\) plus the exponentially small term.

For \(t\ge cn\), bound the tag survival by \(\sbar(cn)\). The first paragraph of this subsection bounds the remaining occupation by \(o_K(1)\) after integration over the stationary law at starts, by dominated convergence. The total start rate is \(\lambda\). Dividing by \(p_n\gtrsim\sbar(n)\) and letting \(K\to\infty\) excludes two infinite ages in every limit. The only remaining weights are determined by \(\E J=\load\), as claimed. The convergence of the exact-level laws implies the same tail limits by averaging.
\end{proof}

\section{One smooth law with many subsequential means}\label{appC}
We prove Theorem~\ref{bandthm}. Fix \(1<\load<s\). First we perturb a finite mixture and find two widely separated levels with different conditional means. We then retain those observations under a convergent succession of perturbations.

\subsection{Adding a slower exponential}

Start with any finite exponential mixture of mean \(m\). Let \(b>0\) and \(B<\infty\) be its extreme rates. With probability \(p=e^{-1/\sqrt\epsilon}\) replace the draw by an exponential of rate \(\epsilon<b\). Multiply every duration by \(c_\epsilon=m/((1-p)m+p/\epsilon)\), which tends to one and is less than one. This preserves the mean. The new rate is \(\epsilon/c_\epsilon\), and the old rates are also divided by \(c_\epsilon\). Call draws from the added component slow and set \(w=p/\epsilon\).

\begin{lemma}\label{twoscales}
As \(\epsilon\downarrow0\), the far-tail mean for the perturbed queue converges to the left endpoint of \eqref{band}. There are also indices \(n(\epsilon)\to\infty\) at which the perturbed tail means converge to \(1/\lambda\).
\end{lemma}
\begin{proof}
For each fixed \(\epsilon\) the limiting mean \(d^{(\epsilon)}\) exists. The root satisfies \(0<\theta<\epsilon/c_\epsilon\). As \(\epsilon\downarrow0\), \(R\to1\) and \(\theta/(1-z)=\lambda R/s\). Thus the density \(g_\epsilon(x)\) tends pointwise to \((\lambda/s)\sbar(x)\), where \(F\) denotes the original mixture. Integrating on \([0,x]\) gives \(B_\epsilon(x)\to1-(\lambda/s)\int_0^x\sbar(t)\,dt\). The perturbed survivals converge in \(L^1\), since their integrals are fixed and their pointwise minima with \(\sbar\) converge in integral to \(m\). Consequently
\[
 d^{(\epsilon)}\ \longrightarrow\
 \int_0^\infty\sbar(x)\left(1-\frac{\lambda}{s}\int_0^x\sbar(t)\,dt\right)^{s-1}dx
 =\frac{1-(1-\load/s)^s}{\lambda}.
\]
This calculation allows mass of \(g_\epsilon\) to escape to infinity.

For the intermediate levels, write \(P_n,p_n\) for the perturbed queue and let \(I\) count its slow jobs in service in stationarity. For this fixed initial mixture,
\begin{equation}
 \PP(I=s)=O(w^s),\qquad P_{\lfloor d/\epsilon\rfloor}\ge c_1 w^{s-1}       \label{two}
\end{equation}
for some \(d,c_1>0\) and all sufficiently small \(\epsilon\). Constants here may depend on the mixture. For the first estimate balance crossings of \(I\) between \(j-1\) and \(j\). The upward rate in state \(j-1\) is at most \(p(\lambda+2sB)\) for small \(\epsilon\), since \(c_\epsilon\ge1/2\), while the downward rate in state \(j\) is at least \(j\epsilon(1-p)\). Iterate the ratio bound.

For the second estimate let \(T=1/\epsilon\) and pre-draw a list of service requirements for successive new starts, including those of jobs already waiting. Among the first \(\lfloor\lambda T/2\rfloor\) draws require at least \(s-1\) slow jobs each longer than \(2T\). This has probability at least \(c_2 w^{s-1}\) by the binomial probability of exactly \(s-1\) successes, since a draw qualifies with probability \(p e^{-2/c_\epsilon}\). Independently there are at least \(3\lambda T/4\) arrivals by \(T\) with probability tending to one.

Take \(0<d<\min\{\lambda/4,\lambda-1/m\}\). If fewer than \(\lfloor\lambda T/2\rfloor\) services have started by \(T\), the arrival test ensures at least \(\lambda T/4\) customers are waiting. Otherwise \(s-1\) servers are blocked through \(2T\), and the test on the list is measurable from the consumed draws. The unused tail of the list is still independent with its original law, by conditioning on the number of draws used. In the next \(T\) time units there is at most one initial completion plus a fresh one-server count. That count is stochastically bounded by the count for the old mixture scaled by \(c_\epsilon\). The law of large numbers and \(c_\epsilon\to1\) give at least \(dT\) net arrivals with conditional probability \(1-o(1)\), uniformly in the consumed history. Thus one of \(N(T),N(2T)\) exceeds or equals \(dT\) with probability at least a constant times \(w^{s-1}\). Stationarity proves \eqref{two}.

Choose \(n\) between \(dT/2\) and \(dT\) with \(p_{n-1}/P_n=o(1)\). Indeed the sum of \(\log(P_{j-1}/P_j)\) over this range is bounded by \(O(1+|\log w|)=o(T)\). In the opening identity \eqref{opening}, openings with a fast job present have mean length at most \(1/b\). All other openings are entirely spent with \(I=s\). Hence
\[
 0\le1-\lambda\widehat d_n
 \le \frac{\lambda p_{n-1}}{bP_n}+\frac{\PP(I=s)}{P_n}
 \longrightarrow0 .
\]
The last ratio is \(O(w)\) by \eqref{two}.
\end{proof}

\subsection{Keeping earlier observations}
\begin{proof}[Proof of Theorem~\ref{bandthm}]
We justify continuity at fixed levels explicitly. Under common arrival times and common uniform quantiles for the services, ordered workloads at arrival epochs are monotone in the service draws. Add the service to the least workload, sort, subtract the interarrival time and take positive parts. Each operation preserves coordinatewise order. Thus for service laws dominated by a fixed stable envelope we can start them all at an empty epoch of the stationary envelope in the past. Starting farther back gives the same processes because all are empty at that epoch. Appendix~\ref{appA} proves stability for the envelope.

For a fixed initial mixture and all \(\epsilon\le\delta\), an envelope survival is
\[
 \min\{1,\sbar(x)+\min(\delta^2,4 e^{-2}/x^2)\}.
\]
Indeed \(p\le\epsilon^2\) for small \(\epsilon\), and \(\epsilon^2 e^{-\epsilon x}\le4 e^{-2}/x^2\). Its mean is at most \(m+O(\delta)\), hence it is stable for small \(\delta\). As \(\epsilon\to0\), the coupled service draws converge almost surely. From a sufficiently early empty epoch the finite event lists up to zero converge with unchanged ordering, since there are no ties. Choose an epoch early enough to include a departure. The identity
\[
 \lambda P_n\widehat d_n=\PP(\text{the last departure before zero left at least }n)
\]
follows from interval coverage. Both probabilities defining \(\widehat d_n\) therefore converge at each fixed \(n\).

Begin with exponential service of mean \(m\). At step \(j\ge1\), choose \(\epsilon_j<2^{-j}\) so small that \(1-c_{\epsilon_j}<2^{-j-2}\), every previously selected tail mean changes by less than \(2^{-j}\), and an intermediate tail mean and a farther tail mean are within \(2^{-j}\) of the right and left endpoints of \eqref{band}, respectively. Both indices can exceed all earlier ones, by Lemma~\ref{twoscales} and convergence for the finite mixture. Take each new rate below half the current least rate.

The products of the scaling factors and of \(1-p_j\) are positive. Each component retains positive limiting weight, and the remaining series of weights is bounded by \(\sum p_j\). For every integer \(k\ge1\) the total moment contribution of the added terms is bounded by \(k!\sum p_j\epsilon_j^{-k}<\infty\). This gives convergence of the laws and moments, including the prescribed mean. To couple the late stages with one stable envelope, fix a large \(J\). Use the survival at stage \(J\) plus \(\sum_{j>J}p_j e^{-\epsilon_j x}\), capped at one. Later rescalings only shorten services, and the added integral tends to zero with \(J\). The continuity argument therefore applies to the limiting queue too.

All rates are bounded above and accumulate at zero. The hazard is the mean rate under weights proportional to the mixture weights times \(e^{-\mathrm{rate}\cdot x}\). Its derivative is minus the variance under these weights, strictly negative. It is smooth and tends to zero since each fixed positive rate range is eventually outweighed by a slower component.

The accumulated changes after step \(j\) are at most \(2^{-j}\), giving the two subsequential limits for the tail means. Since these means average exact levels, the exact lower and upper limits bracket both endpoints. Finally \(|d_{n+1}-d_n|\to0\) by the marked ratio in Proposition~\ref{ratio} and domination by \(S\). The corresponding fact for tail means follows from \(p_n/P_n\to0\). A bounded sequence with vanishing increments visits arbitrarily small neighborhoods of every value between its lower and upper limits, by taking successive crossings. This proves \eqref{band}.
\end{proof}

\section{A finite busy-period certificate}\label{cert}

Use two servers, three rate-one stages per service and arrival rate \(1/5\). The following computation uses only finite paths and a bound for the omitted reward. The program \texttt{check-departures.py} gives the following enclosures using integer arithmetic. Each upper bound is strict.

\begin{center}
\begin{tabular}{r@{\qquad}r@{\qquad}r}
\toprule
Level \(n\)&Lower bound for \(d_n\)&Upper bound for \(d_n\)\\

\midrule
14 & 1.288819640157 & 1.288819640158\\
15 & 1.288818663762 & 1.288818663763\\
16 & 1.288821667477 & 1.288821667478\\
17 & 1.288824980398 & 1.288824980399\\

\bottomrule
\end{tabular}
\end{center}

Start a busy period with a single arrival and stop on emptying. Use uniformization \cite{Jensen} with a clock of rate \(11/5\). At each tick give weight 1 out of 11 to an arrival and 5 to each server, doing nothing if the chosen server is idle. Independent marking of the ticks gives precisely the three required Poisson clocks, as follows by expanding the multinomial probabilities given the tick count. Track the level and the sorted list of remaining stage counts. Each waiting customer has three stages left.

Count departures to \(n\), adding the conditional reward \(h(i,j)\) from \eqref{minstage} at every such departure, where \(i,j\) are the two remaining stage counts just afterwards. The ratio of expected total reward to expected count is \(d_n\), by matching each mark to its busy-period start in the stationary process. The common intensity of starts cancels. Evaluate these two expectations by propagating the probability mass for \(T=6000\) ticks, killing a path also if its level reaches \(H_*=120\). Denote the truncated reward and count by \(A_n,B_n\).

With \(W\) remaining stages including waiting jobs and \(a>1\), one busy tick gives
\[
 \E[a^{W'}\mid\text{state}]\le a^W q(a),\qquad
 q(a)=(a^3+5/a+5)/11.
\]
For \(a=9/8\), \(q(a)<1\). Iteration, dropping paths when empty, bounds the expected ticks beyond \(T\) by \(a^3 q(a)^T/(1-q(a))\). For \(b=5/4\), \(q(b)<1\) as well. Freezing the process at the first hit of \(H_*\) or emptying keeps the expected \(b^W\) at most \(b^3\) at every step. A hit requires \(W\ge3H_*-4\), so its probability is at most \(b^{7-3H_*}\). Expected work decreases by at least \(2/11\) per busy tick. Summing this drift bounds the expected remaining ticks at a hit by \(33H_*/2\), since \(W\le 3H_*\).

Adding both bounds gives less than \(\epsilon=10^{-29}\) omitted ticks in expectation. Each can contribute at most one departure and at most 3 in expected reward. Thus
\[
 A_n/(B_n+\epsilon)\ \le\ d_n\ \le\ (A_n+3\epsilon)/B_n .
\]
Rounding outwards gives the table. In particular \(d_{15}<d_{16}\), sufficient by itself to refute the increasing-rate implication.

The same program checks Table~\ref{bias}, Example~\ref{H2} and the inequalities in the eight-stage calculation by rational intervals. For Example~\ref{defective} it integrates \(e^{-ax}(1+x)^{-k}\) for \(a=1,2\) and \(k=3,5\). On \(x=j+1-t\), \(0\le t\le1\), expand \(e^{at}(1-t/(j+2))^{-k}\) through degree 120. Positivity of its coefficients bounds the remainder by \((2/3)^{121}27\cdot4^k\), by evaluating at \(3/2\). The integral beyond 40 is at most \(e^{-40}\).

\end{document}